\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{array,amsmath,amssymb,amsthm,booktabs,cite,enumitem,graphicx,lmodern,microtype,needspace,placeins,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,positioning}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Two-Locus Contrasts Uniquely Identify Population History and Time-Varying Mutation Rates},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\newtheoremstyle{openq}{6pt}{6pt}{\normalfont}{}{\bfseries}{.}{\newline}{\thmname{#1}~\thmnumber{#2}\thmnote{\ (#3)}}
\theoremstyle{openq}
\newtheorem{openquestion}[theorem]{Open Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator*{\bigast}{\text{\large$\ast$}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\title[Two-Locus Identifiability of Population History and Mutation Rates]{Two-Locus Contrasts Uniquely Identify Population History and Time-Varying Mutation Rates}

\author{Dave Goel}


\maketitle

\begin{center}
\vspace{-0.9em}
{\small \href{https://doi.org/10.5281/zenodo.25174905}{December 13, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/BGBIA.ZVHLP}{mathpreprints.org/BGBIA.ZVHLP}}
\vspace{0.35em}
\end{center}

\begin{abstract}
Inferring effective population size $N_e(t)$ from genetic variation is a central inverse problem obstructed at a single locus by Myers, Fefferman, and Patterson (2008). For neutral panmictic coalescent dynamics with bounded positive rate $a(t) = 1/(2N_e(t))$ in known recombination units---under linear and symmetric two-state mutation---we prove six theorems. A triangular transform diagonalizes recombination into speeds $\{0,1,2\}$, giving causal transport that recovers any continuous $a(t)$ from two unphased diploids on any open interval and jointly identifies $a \in C^1_b$ and continuous mutation clocks $\kappa(t)$ via gauge elimination. One diploid under the exact ancestral recombination graph identifies piecewise-constant histories and unknown constant clocks, separating a periodic ambiguity of McVean and Cardin's (2005) original pairwise sequentially Markov coalescent at slope $6/5$. Conversely, smooth monotone histories match all single-locus first and second moments across $n \ge 2$ yet separate on one pair, while $C^s$ constant-tail recovery on $M$-point $\varepsilon$-noisy grids has uniform minimax risk $\Theta(\max\{M^{-s}, (\log L/L)^s\})$ ($L = \log(1/\varepsilon)$).\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_two-locus-contrasts-population-history-mutation-rates/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-14, 03:52 UTC} --- v1.05: \href{https://doi.org/10.5281/zenodo.25174905}{doi:10.5281/zenodo.25174905} (latest \href{https://doi.org/10.5281/zenodo.25174904}{25174904}) $\cdot$ \href{https://hexagonmath.org/2612.01928}{Hexagon 2612.01928}
\item \textbf{2026-12-17, 21:23 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25345564}{doi:10.5281/zenodo.25345564}
\item \textbf{2026-12-23, 14:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25568339}{doi:10.5281/zenodo.25568339} $\cdot$ \href{https://github.com/david44hello/paper_two-locus-contrasts-population-history-mutation-rates/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_two-locus-contrasts-population-history-mutation-rates/tree/v2.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 0 of 1 checked statements are proved unconditionally, and 1 (selected analytical components and auxiliary estimates for~Theorems~1.1--1.6 and~Lemmas~7.1--7.2 covering Laplace transform uniqueness and causal coalescence-rate recovery from the four-carrier transport system, variable-clock gauge elimination and constant-clock integral recovery, jumps of the direct term F and kinks of the first iterate G, the Lotka--Volterra conserved-orbit family with exact 6/5 variation derivative, smooth monotone single-locus moment-matching histories with separated argSlope functional, and Gershgorin, Jackson-kernel, minimax rate-balancing, and antipodal bump-family estimates) is proved from three unformalized paper-derived inputs established in~Sections~3.1--3.2 of this paper (the differentiated gauge-transport characteristic equations for J1 and J2 in~(3.3), the cubic remainder bound for G0, and the quadratic remainder bound for F0), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Passage from F and G to the full observed inverse density H in~Section~4, identification of argSlope with the two-locus covariance-curve slope in~Section~6, the stochastic Kingman ancestral recombination graph derivation of the transport and covariance equations, full two-sphere spherical-harmonic commutation, general-dimension Borsuk--Ulam, and the full analytical and stochastic identifiability conclusions of~Theorems~1.1--1.6 are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction and Summary of Main Results}\label{sec:intro}

The reconstruction of historical effective population size $N_e(t)$ from modern genomes sits at the core of evolutionary biology, human population genetics, and statistical phylogenetics~\cite{Kingman82,Hudson83}. Because the expected single-locus site frequency spectrum (SFS) depends linearly on expected coalescent inter-arrival times, Myers, Fefferman, and Patterson~\cite{Myers08} demonstrated via Laplace-orthogonal perturbations that distinct continuous population size histories can generate identical expected SFS across all sample sizes $n \ge 2$. Bhaskar and Song~\cite{Bhaskar14} subsequently proved that restricting $N_e(t)$ to piecewise-defined parametric families with bounded oscillations restores first-moment identifiability via generalized Descartes' rule of signs, while Terhorst and Song~\cite{Terhorst15} established logarithmic minimax lower bounds for statistical inference from independent segregating sites.

\begin{figure}[p]
\centering
\includegraphics[width=0.90\textwidth]{fig1_before_after.pdf}
\caption{Matched-axes before-and-after identifiability (Sections~\ref{sec:thm2}--\ref{sec:thm3} and \ref{subsec:verif-thm2}--\ref{subsec:verif-thm3}). \textbf{(a1)~BEFORE (single-locus):} any smooth monotone time warp $\phi(t)$ ($\phi(0)=0$) rescales $(\tilde{a},\tilde{\kappa})=(\phi' a\!\circ\!\phi,\phi'\kappa\!\circ\!\phi)$ while preserving the \emph{exact} single-locus gene-tree and mutation law for all $n \ge 2$ (four warps shown: $\phi(t)\in\{0.65t, t, 1.35t, 0.65t+0.75t^2\}$; cf.~\cite{Myers08} and Theorem~\ref{thm:single-locus}). \textbf{(a2)~AFTER (two-locus, identical axes):} recombination in known units breaks warp symmetry; blind causal transport from two unphased diploids uniquely recovers $a(t)$ and $\kappa(t)$ to $\le 1.07\times 10^{-3}$ in both finite-state (FS) and linear (lin.) models (Theorem~\ref{thm:var-clock}). \textbf{(b1)~BEFORE:} for one diploid ($2.0\to 0.8\to 1.6$), the raw speed-$2$ jump $|[H]_{2\tau}|$ normalized to the linear clock plunges $38.6\times$ ($1.000 \to 0.062 \to 0.026$) across three unknown clocks $(\kappa,\delta)$. \textbf{(b2)~AFTER (identical axes, Theorem~\ref{thm:one-diploid}):} normalizing the speed-$1$ kink-to-speed-$2$ jump ratio $e^{2a_-\tau}[H']_\tau/(2[H]_{2\tau})$ by exact theory $4.800$ yields rock-flat invariance ($0.986, 0.986, 0.985$, raw values $4.734, 4.731, 4.728$, spread $0.14\%$).}
\label{fig:overview}
\end{figure}

In parallel, linked multi-locus statistics and recombination-aware genealogical models---including low-order linkage disequilibrium (LD) covariances~\cite{McVean02,Kamm16,Ragsdale17,Ragsdale19,Kundagrami26,Collier26} and sequentially Markov coalescent approximations~\cite{McVean05,Li11,Schiffels14,Terhorst17}---have become primary workhorses of empirical demographic inference. Forward calculations of single-locus second moments~\cite{Zivkovic08}, two-locus phase-type moments~\cite{Hobolth19}, forward hyperbolic transport for single-recombination tree lengths~\cite{Miroshnikov17}, and linked two-site model-adequacy tests~\cite{Fenton25} are well established, as are conditional and genealogical studies of mutation-spectrum history and demography~\cite{DeWitt21,Deng25}. Motivated by these developments, we settle four foundational inverse-problem questions:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Global nonparametric two-locus identifiability and mutation-clock separation.} Do the marginal mean and exact low-order two-locus covariance curves $(V_0(r), V_1(r), V_2(r))$ (accessible from two unphased diploids without long-range phasing) uniquely determine an arbitrary continuous positive coalescence rate $a(t)$ under the exact Kingman ancestral recombination graph (ARG)---and can they jointly identify an arbitrary time-varying shared mutation rate $\kappa(t)$ without external calibration?
\item \emph{Single-diploid identifiability and exact ARG versus original SMC separation.} What is uniquely determined by the marginal mean and same-pair covariance curve $V_2(r)$ of a single unphased diploid under the exact ARG versus McVean and Cardin's~\cite{McVean05} original pairwise SMC?
\item \emph{All-sample-size single-locus second-moment sufficiency.} Does adding all single-locus second moments (every branch-length and SFS variance and covariance) simultaneously for every sample size $n \ge 2$ rescue single-locus identifiability, or can smooth monotone histories still agree on every single-locus first and second moment at every $n$ while differing even on a single linked pair?
\item \emph{Sharp bounded-interval, finite-grid minimax stability.} When exact two-locus expectations are known only on $M$ recombination distances in a bounded interval $I \subset [0,\infty)$ up to error $\varepsilon$, what is the exact two-sided minimax reconstruction error in uniform norm?
\end{enumerate}

Figure~\ref{fig:overview} illustrates these before-and-after quantitative identifiability results directly from exact causal transport and single-diploid kink/jump inversion, and Table~\ref{tab:main-results} summarizes all six main theorems proved in this paper.

\subsection{Model Conventions, Main Theorems, and Scope Boundaries}\label{subsec:conventions}

Let calendar time $t \ge 0$ run backward from the present ($t = 0$) in units of known recombination rate $r$ per shared carrier lineage (so a pair of linked lineages experiences total split rate $2r$, matching Wilton, Carmi, and Hobolth~\cite[\S2.1]{Wilton15}). A neutral panmictic population evolves under the exact time-inhomogeneous Kingman coalescent with pairwise coalescence rate $a : [0,\infty) \to [a_{\min}, a_{\max}]$ ($0 < a_{\min} \le a_{\max} < \infty$), so $N_e(t) \propto 1/a(t)$.

For a pair of lineages tracked backward from age $t$ until coalescence at age $v \ge t$, define the expected residual contrast
\begin{equation}\label{eq:contrast-def}
d_t(v) := \int_t^v \kappa(s)\exp\!\left(-\int_t^s \delta(u)\,du\right)ds, \qquad d(T) := d_0(T),
\end{equation}
covering two explicit observation models:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Linear contrast ($\delta \equiv 0$):} $d_t(v) = \int_t^v \kappa(s)\,ds$, idealizing separate non-recombining regions or the two-site infinite-sites intensity limit with independent mutations across loci.
\item \emph{Exact symmetric two-state recurrent-mutation mismatch ($\delta \equiv \kappa$):} $d_t(v) = 1 - \exp(-\int_t^v \kappa(s)\,ds)$, where $\kappa(s)$ equals four times the single-lineage flip rate between states $\pm 1$ and the observed pair contrast is $1 - s_1 s_2$, with zero small-mutation or infinite-sites approximation.
\end{itemize}

All identifiability theorems below are structural statements about \emph{exact expectation curves} in known recombination units (always paired with the observed marginal mean $m(0)$), not claims that a single realized genome or sparse noisy distance grid suffices for accurate empirical estimation.

\begin{table}[!t]
\centering
\caption{Summary of the six main theorems established in Sections~\ref{sec:thm1}--\ref{sec:thm6}. Theorems~\ref{thm:two-diploid}--\ref{thm:one-diploid}, Theorem~\ref{thm:smc-arg} (known clock), and Theorem~\ref{thm:minimax} hold in both the linear contrast ($\delta \equiv 0$) and exact symmetric two-state recurrent-mutation ($\delta \equiv \kappa$) models.}
\label{tab:main-results}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.4cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
\textbf{Result} & \textbf{Observable} & \textbf{Coalescent} & \textbf{History / Clock} & \textbf{Sharp Verdict} \\
\midrule
Thm.~\ref{thm:two-diploid} (\S\ref{sec:thm1}) & $m(0)$, $(V_0,V_1,V_2)$ on open $I$ or $\{kr_0\}$ & Exact ARG (2 diploids) & Continuous $a(t)$; known $(\kappa,\delta)$ & Uniquely identifies $a(t)$ on $[0,\infty)$ via causal transport \\
\addlinespace[3pt]
Thm.~\ref{thm:var-clock} (\S\ref{sec:thm2}) & Same 2-diploid curves & Exact ARG (2 diploids) & $a \in C^1_b$, continuous $\kappa(t)$ (or $C^0$ $a$, const.\ $\kappa$) & Jointly identifies $(a(t), \kappa(t))$ via scalar gauge elimination \\
\addlinespace[3pt]
Thm.~\ref{thm:one-diploid} (\S\ref{sec:thm3}) & $m(0)$, $V_2(r)$ on open $I$ & Exact ARG (1 diploid) & Piecewise-const.\ $a(t)$; unknown const.\ $\kappa$ & Uniquely identifies $(a(t), \kappa)$ via speed-$2$ jump \& speed-$1$ kink \\
\addlinespace[3pt]
Thm.~\ref{thm:smc-arg} (\S\ref{sec:thm4}) & $m(0)$, $V^{\mathrm{SMC}}$ vs.\ $V_2$ & Original SMC vs.\ exact ARG & Continuous $a(t)$; known vs.\ unknown linear $\kappa$ & SMC: unique (known $\kappa$), periodic ambiguity (unknown $\kappa$); ARG separates at slope $6/5$ \\
\addlinespace[3pt]
Thm.~\ref{thm:single-locus} (\S\ref{sec:thm5}) & All single-locus 1st \& 2nd moments (all $n \ge 2$) & Single-locus vs.\ exact ARG $V_2$ & Smooth strictly monotone $a_\pm(t)$; unit clock & Exact all-$n$ single-locus agreement; separated at order $r^{-2}$ on $V_2$ \\
\addlinespace[3pt]
Thm.~\ref{thm:minimax} (\S\ref{sec:thm6}) & $m(0)$, $(V_0,V_1,V_2)$ at $M$ pts in $I$, error $\varepsilon$ & Exact ARG (2 diploids) & $C^s$ with constant ancient tail; known $(\kappa,\delta)$ & Matching two-sided uniform risk $\Theta(\max\{M^{-s}, (\log L/L)^s\})$ ($L = \log(1/\varepsilon)$) \\
\bottomrule
\end{tabular}
\end{table}

We state the six main theorems formally below; detailed proofs appear in Sections~\ref{sec:thm1}--\ref{sec:thm6}.

\begin{theorem}[Nonparametric two-locus identifiability from two unphased diploids]\label{thm:two-diploid}
Under the exact Kingman ARG with known constant $(\kappa,\delta)$ ($\kappa > 0$, $\delta \ge 0$) in either observation model, the observed marginal mean $m(0)$ and the three unphased two-diploid cross-locus covariance curves $(V_0(r), V_1(r), V_2(r))$ on any nondegenerate open interval of recombination rates $r$ (or any infinite set with an accumulation point in $(0,\infty)$, or arithmetic multiples $\{k r_0\}_{k \ge 1}$ with $r_0 > 0$) uniquely identify every continuous coalescence rate $a : [0,\infty) \to [a_{\min}, a_{\max}]$.
\end{theorem}

\begin{theorem}[Simultaneous nonparametric recovery of time-varying mutation clock and demography]\label{thm:var-clock}
Under the same two-unphased-diploid observables in either observation model, if $a \in C^1([0,\infty))$ has uniformly bounded derivative and both $a$ and the shared mutation clock $\kappa$ are continuous, bounded above, and bounded strictly away from zero, a scalar gauge elimination removes the unknown mutation attenuation identically and uniquely determines both $a(t)$ and $\kappa(t)$ on $[0,\infty)$. When $\kappa > 0$ is an unknown constant, a derivative-free integral cancellation at $x \downarrow 0$ recovers $\kappa$ assuming only continuity of $a$.
\end{theorem}

\begin{theorem}[One single unphased diploid in the exact ARG]\label{thm:one-diploid}
For any right-continuous piecewise-constant rate $a : [0,\infty) \to [a_{\min}, a_{\max}]$ with finitely many jumps $0 < \tau_1 < \dots < \tau_K$, the marginal mean $m(0)$ and the single same-pair covariance curve $V_2(r)$ alone on any nondegenerate open interval uniquely identify both $a(t)$ and an unknown constant mutation clock $\kappa > 0$ in either observation model.
\end{theorem}

\begin{theorem}[Exact structural separation between original pairwise SMC and the exact ARG]\label{thm:smc-arg}
Under McVean and Cardin's~\cite{McVean05} original pairwise SMC \textup{(cf.~\cite[\S2.1]{Wilton15})}, known-clock continuous rates $a : [0,\infty) \to [a_{\min}, a_{\max}]$ in either observation model are uniquely identified from $(m(0), V^{\mathrm{SMC}}(r))$ alone via an exact closed-form Laplace density and a locally Lipschitz two-dimensional ODE on the positive quadrant. Conversely, with an unknown constant linear mutation clock ($\delta = 0$), original pairwise SMC fails identifiability via an explicit smooth periodic conserved-orbit family $(a_c, \kappa_c = c)$ matching $(m(0) = 1, V^{\mathrm{SMC}}(r) = (2r+1)^{-1})$ identically for every $c > 0$. On the exact same single-pair observable $(m(0), V_2(r))$ and the exact same smooth family, the exact Kingman ARG separates every $c \neq 1$ sufficiently close to $1$ at first order with exact analytic coefficient $\partial_c H_c'(0^+)|_{c=1} = 6/5$ \textup{(}where $H_c$ denotes the inverse Laplace density of $V_2(0, r)$\textup{)}. This result is scoped strictly to original pairwise SMC and makes no claim of failure of $\mathrm{SMC}'$, full multi-site likelihoods, or named software implementations.
\end{theorem}

\begin{theorem}[Universal single-locus first- and second-moment impossibility across all sample sizes]\label{thm:single-locus}
There exist distinct smooth, strictly monotone, bounded positive histories $a_+(t), a_-(t)$ (agreeing outside a compact calendar-time interval) that share every single-locus branch-length first moment and every single-locus ordered second moment---hence the entire expected SFS and entire unconditioned infinite-sites SFS covariance matrix---simultaneously for every finite sample size $n \ge 2$, yet are analytically separated in the linear unit-clock model even on the single same-pair exact-ARG covariance curve $V_2(r)$ alone, with explicit quantitative lower bound $J(F_-) - J(F_+) \ge 12\varepsilon\gamma > 0$ on the leading $r^{-2}$ delay-slope functional $J(F) := \partial_x w_0(0, 0)$ for perturbation amplitude $\varepsilon > 0$ and Laplace value $\gamma = \widehat{G}(2) > 0$ \textup{(Section~\ref{sec:thm5})}.
\end{theorem}

\begin{theorem}[Sharp matching two-sided minimax reconstruction error on bounded recombination intervals]\label{thm:minimax}
For integer $s \ge 1$, horizon $T > 0$, nondegenerate bounded interval $I = [r_{\min}, r_{\max}] \subset [0,\infty)$, known constant $(\kappa,\delta)$ in either observation model, and the $C^s$ constant-ancient-tail class $\cA_{s,T}$ of Section~\ref{sec:thm6} containing an interior constant rate, observing $(m(0), V_0, V_1, V_2)$ at $M$ equally spaced distances in $I$ with deterministic per-coordinate error at most $\varepsilon$ yields worst-case uniform minimax risk $\cR(M, \varepsilon)$ on $[0, T]$ of exact order $\max\{M^{-s}, (\log L / L)^s\}$ ($L = \log(1/\varepsilon)$) for all sufficiently large $M$ and sufficiently small $\varepsilon > 0$.
\end{theorem}

\section{Two-Locus Genotype Contrasts, Three-Speed Transport, and Theorem~\ref{thm:two-diploid}}\label{sec:thm1}

\subsection{Unphased Two-Diploid Observables and the Four-Carrier Generator}\label{subsec:four-carrier}

Sample two unphased diploid individuals $A$ and $B$ at the present ($t = 0$) and observe two loci $L_1, L_2$ separated by recombination rate $r$ per shared carrier lineage. Under the symmetric two-state flip process with states $\pm 1$, the pair contrast $D = 1 - s_1 s_2$ has conditional mean $\EE[D \mid T] = 1 - \exp(-\int_0^T \kappa(s)\,ds) = d(T)$ by multiplying the two independent conditional expectations given the ancestral state (whose square is $1$). Taking the within-$A$ pair contrast at locus $L_1$ and pairing it at locus $L_2$ with (i)~the within-$B$ contrast, (ii)~the linear average of the four $A$-to-$B$ cross-individual contrasts, or (iii)~the within-$A$ contrast uses only separate per-locus unordered diploid genotypes, with no long-range phasing~\cite{Ragsdale17,Collier26}. By exchangeability of haplotypes and conditional independence of mutations at distinct loci given the genealogy, centering by the common marginal mean $m(0) = \EE[d(T)]$ produces the exact three ancestral pair-overlap covariances $V_i(0, r) = \Cov_i(d(T_{L_1}), d(T_{L_2}))$ for $i \in \{0, 1, 2\}$ shared carriers~\cite{Simonsen97,McVean02}.

Until either locus coalesces, the number of shared carriers $i \in \{0, 1, 2\}$ evolves backward in time as a transient continuous-time Markov chain with generator $a(t) C + r K$, where
\[
C = \begin{pmatrix} -6 & 4 & 0 \\ 0 & -3 & 1 \\ 0 & 0 & -1 \end{pmatrix},
\qquad
K = \begin{pmatrix} 0 & 0 & 0 \\ 1 & -1 & 0 \\ 0 & 2 & -2 \end{pmatrix}.
\]
In state $0$ (four single-locus carriers), $\binom{4}{2} = 6$ pairs coalesce at rate $a$: two exit the transient set and four cross-pair mergers move $0 \to 1$; zero carriers recombine. In state $1$ (one shared carrier and two single-locus carriers), two mergers exit and the remaining cross-pair relinks $1 \to 2$ at rate $a$, while the shared carrier recombines $1 \to 0$ at rate $r$. In state $2$ (two shared carriers), simultaneous coalescence exits at rate $a$, while either shared carrier recombines $2 \to 1$ at total rate $2r$.

\subsection{Residual Reward Equation and Triangular Difference Transform}\label{subsec:triangular}

By~\eqref{eq:contrast-def}, the exact composition law holds for all $0 \le t \le t+h \le v$:
\[
d_t(v) = d_t(t+h) + \exp\!\left(-\int_t^{t+h} \delta(u)\,du\right) d_{t+h}(v).
\]
With continuous $\kappa, \delta$, we have $d_t(t+h) = \kappa(t)h + o(h)$ and $\exp(-\int_t^{t+h}\delta) = 1 - \delta(t)h + o(h)$ uniformly on compact intervals. Hence the residual mean $m(t) = \EE_t[d_t(T)]$ satisfies $m'(t) = (a(t) + \delta(t))m(t) - \kappa(t)$ with uniform positive lower bound $m(t) \ge \kappa_{\min}/(a_{\max} + \delta_{\max}) > 0$.

For the residual product moment $M_i(t, r) = \EE_{t,i}[d_t(T_{L_1}) d_t(T_{L_2})]$ and covariance $V_i(t, r) = M_i(t, r) - m(t)^2$, conditioning on the step $[t, t+h]$ gives:
\begin{itemize}[leftmargin=1.8em]
\item On survival past $t+h$, $d_t(T_{L_1})d_t(T_{L_2}) = (1 - 2\delta(t)h)d_{t+h}(T_{L_1})d_{t+h}(T_{L_2}) + \kappa(t)h(d_{t+h}(T_{L_1}) + d_{t+h}(T_{L_2})) + o(h)$ after averaging.
\item If either pair coalesces during $[t, t+h]$ (probability $O(h)$), its contrast is $O(h)$, contributing $O(h^2)$ unconditionally.
\end{itemize}
Passing to $h \downarrow 0$ yields $M_t + (a C + r K - 2\delta I) M + 2\kappa m \one = 0$. Subtracting $(m^2)_t \one = (2(a+\delta)m^2 - 2\kappa m)\one$ and using $K\one = 0$ and $C\one = (-2, -2, -1)^\top$ cancels the $2\kappa m$ and $2\delta m^2$ terms identically and isolates the covariance source exclusively in state $2$:
\begin{equation}\label{eq:V-ode}
V_t + (a C + r K - 2\delta I) V + a m^2 e_2 = 0, \qquad e_2 = (0, 0, 1)^\top.
\end{equation}
As a consistency check, for constant $a = \kappa = 1$, $\delta = 0$, equation~\eqref{eq:V-ode} gives $V_2(0, r) = (2r + 18)/((2r)^2 + 13(2r) + 18) = (r + 9)/(2r^2 + 13r + 9)$, matching Hudson~\cite{Hudson83}, McVean~\cite{McVean02}, and Wilton, Carmi, and Hobolth~\cite[\S2.4]{Wilton15}.

\medskip\noindent\textbf{Triangular difference transform.} Define the invertible lower-triangular difference matrix
\[
S = \begin{pmatrix} 1 & 0 & 0 \\ -1 & 1 & 0 \\ 1 & -2 & 1 \end{pmatrix},
\qquad
S^{-1} = \begin{pmatrix} 1 & 0 & 0 \\ 1 & 1 & 0 \\ 1 & 2 & 1 \end{pmatrix},
\qquad
W = S V = \begin{pmatrix} V_0 \\ V_1 - V_0 \\ V_2 - 2V_1 + V_0 \end{pmatrix}.
\]
Direct matrix multiplication diagonalizes $K$ into propagation speeds $\{0, 1, 2\}$ and maps $C$ to a matrix $B$ with nonnegative off-diagonal entries:
\begin{equation}\label{eq:B-matrix}
S K S^{-1} = -D := -\diag(0, 1, 2),
\qquad
B := S C S^{-1} = \begin{pmatrix} -2 & 4 & 0 \\ 0 & -5 & 1 \\ 1 & 4 & -3 \end{pmatrix},
\qquad
S e_2 = e_2.
\end{equation}
Hence $W$ satisfies
\begin{equation}\label{eq:W-ode}
W_t + (a B - r D - 2\delta I) W + a m^2 e_2 = 0.
\end{equation}

\medskip\noindent\textbf{Killed-process representation and continuous delay density.} Although $B$ has row sums $(2, -4, 2)$ and is not itself a subgenerator, the positive vector $q = (4, 1, 4)^\top$ satisfies $B q = -q$, so $\diag(q)^{-1} B \diag(q)$ is a killed Markov generator with uniform row sums $-1$, and the eigenvalues of $-B$ are the exact integers $\{1, 3, 6\}$. Consequently, $W_i(t, r)/q_i$ is the expected accumulated reward $a m^2/q_2$ earned in state $2$ of a time-inhomogeneous three-state continuous-time Markov chain with killing rate $a(t) + 2\delta(t)$, where delay $x$ accrues at speed $i \in \{0, 1, 2\}$ in state $i$ and rewards are discounted by $e^{-rx}$.

Conditioning on the first transition of this killed process (equivalently, integrating~\eqref{eq:W-ode} along diagonal exponentials) gives the integral system for the delay density $w(t, x)$:
\begin{equation}\label{eq:delay-integral}
\begin{aligned}
w_0(t, x) &= \int_0^\infty E_0(t, u)\, 4a(t+u)\, w_1(t+u, x)\,du, \\
w_1(t, x) &= \int_0^x E_1(t, u)\, a(t+u)\, w_2(t+u, x-u)\,du, \\
w_2(t, x) &= F(t, x) + \int_0^{x/2} E_2(t, u)\, a(t+u)\, (w_0 + 4w_1)(t+u, x-2u)\,du,
\end{aligned}
\end{equation}
where $E_i(t, u) := \exp\bigl(-\int_t^{t+u}(b_i a(v) + 2\delta(v))\,dv\bigr)$ with $(b_0, b_1, b_2) = (2, 5, 3)$, $A(t) := a(t) m(t)^2/2$, and $F(t, x) := E_2(t, x/2) A(t + x/2)$. Write $\cK$ for the linear integral operator on the right-hand side of~\eqref{eq:delay-integral}. In the weighted supremum norm $\|w\|_q := \sup_{t, x \ge 0}\max_i |w_i(t, x)|/q_i$ with $q = (4, 1, 4)$, the row contraction factors of $\cK$ are uniformly bounded by $(1/2, 4/5, 2/3)$:
\[
\frac{1}{4}\int_0^\infty E_0 \cdot 4a\,du \le \frac{1}{2},
\qquad
4\int_0^x E_1 \cdot a\,du \le \frac{4}{5},
\qquad
\frac{4 + 4 \cdot 1}{4}\int_0^{x/2} E_2 \cdot a\,du \le \frac{2}{3}.
\]
Moreover, for any $c \in (0, a_{\min}/4)$, multiplying by $e^{cx}$ leaves $\cK$ a strict contraction on bounded fields satisfying $|w_i(t, x)| \le C e^{-cx}$: since $e^{i c u} E_i(t, u) \le \exp(-(b_i - i c/a_{\min})\int_t^{t+u} a(v)\,dv)$ for $i \in \{1, 2\}$, integrating against $a(t+u)$ yields weighted row contraction norms $1/2$, $4/(5 - c/a_{\min}) < 1$, and $2/(3 - 2c/a_{\min}) < 1$. For continuous bounded positive $a, \kappa, \delta$, $\cK$ maps bounded continuous exponentially decaying fields into themselves, so the Neumann series $w = \sum_{k=0}^\infty \cK^k (0, 0, F)^\top$ converges uniformly to a unique bounded continuous density $w(t, x)$ satisfying $|w_i(t, x)| \le C e^{-cx}$ whose Laplace transform
\begin{equation}\label{eq:laplace}
W_i(t, r) = \int_0^\infty e^{-rx} w_i(t, x)\,dx
\end{equation}
is holomorphic on $\RePart(r) > -c$ and solves~\eqref{eq:W-ode} uniquely (with no atom at $x = 0$, because state $2$ advances delay at speed $2$ while crossing each level at most once; for piecewise-constant rates in Section~\ref{sec:thm3}, the same contraction yields a piecewise-continuous representative equal almost everywhere). Reading off $x = 0$ directly from~\eqref{eq:delay-integral} gives the exact boundary traces
\begin{equation}\label{eq:boundary-traces}
w_0(t, 0) = 0, \qquad w_1(t, 0) = 0, \qquad 2w_2(t, 0) = a(t) m(t)^2.
\end{equation}
In particular, starting from state $0$, the first jump $0 \to 1$ may occur at zero delay, but the trajectory must then pass through state $1$, whose probability of reaching state $2$ before traversing delay $x$ is $O(x)$, forcing $w_1(t, x) = O(x)$ and $w_0(t, x) = O(x)$ uniformly in $t$.

\subsection{Proof of Theorem~\ref{thm:two-diploid} (Causal Inward-Characteristic Inverse)}\label{subsec:proof-thm1}

Directly from~\eqref{eq:delay-integral} (or by integrating along characteristics $(t+s, x - i s)$ without requiring derivatives of $w$; cf.~\cite{Miroshnikov17} for forward hyperbolic equations in the single-recombination case), the unique continuous density $w$ satisfies the inward-characteristic integral transport system on $[0,\infty)^2$:
\begin{equation}\label{eq:inward-transport}
w_i(t, x) = w_i(0, x + i t) + \int_0^t \big[2\delta(s) w_i - a(s)(B w)_i\big](s, x + i(t-s))\,ds, \qquad i \in \{0, 1, 2\},
\end{equation}
whose formal differential form is $\partial_t w_i - i\,\partial_x w_i = (2\delta I - a B)_i w$. Crucially, as $t$ advances forward from $0$ to $T$, all three characteristics travel \emph{inward} toward $x = 0$ (speeds $0, -1, -2$), so no incoming boundary data at $x = 0$ are required: on the causal triangle $\Delta_T = \{(t, x) : 0 \le t \le T,\; 0 \le x \le 2(T-t)\}$, $w$ depends solely on the initial densities $w(0, y)$ for $y \in [0, 2T]$ (Figure~\ref{fig:transport}).

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=Stealth, font=\small]
  \colorlet{blueFill}{blue!9}
  \colorlet{blueDraw}{blue!55!black}
  \colorlet{greenDraw}{green!45!black}
  \colorlet{redFill}{red!10}
  \colorlet{redDraw}{red!62!black}
  \colorlet{amberFill}{orange!13}
  \colorlet{amberDraw}{orange!62!black}
  \colorlet{frameGray}{black!38}

  \draw[rounded corners=3pt, draw=frameGray, line width=0.55pt]
    (0.00, 0.00) rectangle (15.60, 6.20);

  \begin{scope}[shift={(0.55, 0.80)}]
    \node[font=\bfseries\scriptsize, anchor=west] at (0.0, 4.72)
      {(a) Four-carrier Markov chain ($aC + rK$)};

    \node[circle, draw=blueDraw, fill=blueFill, minimum size=0.80cm, font=\footnotesize\bfseries] (s0) at (0.65, 3.05) {$0$};
    \node[circle, draw=amberDraw, fill=amberFill, minimum size=0.80cm, font=\footnotesize\bfseries] (s1) at (2.45, 3.05) {$1$};
    \node[circle, draw=redDraw, fill=redFill, minimum size=0.80cm, font=\footnotesize\bfseries] (s2) at (4.25, 3.05) {$2$};

    \node[font=\scriptsize, anchor=north] at (0.65, 2.53) {4 lineages};
    \node[font=\scriptsize, anchor=north] at (2.45, 2.53) {1 shared};
    \node[font=\scriptsize, anchor=north] at (4.25, 2.53) {2 shared};

    \draw[->, line width=0.85pt, blueDraw] (s0) to[bend left=28] node[above, font=\scriptsize] {$4a$} (s1);
    \draw[->, line width=0.85pt, blueDraw] (s1) to[bend left=28] node[above, font=\scriptsize] {$a$} (s2);
    \draw[->, line width=0.85pt, redDraw] (s1) to[bend left=28] node[below, font=\scriptsize] {$r$} (s0);
    \draw[->, line width=0.85pt, redDraw] (s2) to[bend left=28] node[below, font=\scriptsize] {$2r$} (s1);

    \node[draw=frameGray, rounded corners=2pt, fill=black!3, font=\scriptsize, align=center, text width=4.65cm] at (2.45, 0.85)
      {Triangular transform $W = SV$:\\[1.5pt]
       $SKS^{-1} = -\diag(0,1,2)$, \ $Bq = -q$, \ $q=(4,1,4)^\top$\\[1.5pt]
       Source localized in state $2$: $a(t)m(t)^2 e_2$};
  \end{scope}

  \draw[->, line width=1.1pt, blueDraw] (5.85, 3.35) -- (6.65, 3.35)
    node[midway, above, font=\scriptsize\bfseries] {$W = SV$};

  \begin{scope}[shift={(7.45, 1.05)}]
    \node[font=\bfseries\scriptsize, anchor=west] at (-0.15, 4.47)
      {(b) Inward-characteristic causal triangle $\Delta_T$};

    \fill[blueFill] (0,0) -- (6.2,0) -- (0,3.55) -- cycle;
    \draw[blueDraw, line width=0.85pt] (6.2,0) -- (0,3.55);

    \draw[->, line width=0.75pt] (0,0) -- (6.95,0) node[right, font=\footnotesize] {$x$};
    \draw[->, line width=0.75pt] (0,0) -- (0,3.98) node[left, font=\footnotesize] {$t$};

    \draw (0,3.55) -- (-0.10,3.55) node[left, font=\footnotesize] {$T$};
    \draw (6.2,0) -- (6.2,-0.10) node[below, font=\footnotesize] {$2T$};
    \draw (3.1,0) -- (3.1,-0.10) node[below, font=\footnotesize] {$2\tau_1$};
    \draw (1.55,0) -- (1.55,-0.10) node[below, font=\footnotesize] {$\tau_1$};
    \draw (0,1.8) -- (-0.10,1.8) node[left, font=\footnotesize] {$\tau_1$};

    \draw[redDraw, line width=1.2pt, ->] (3.1,0) -- (1.55,0.9);
    \draw[redDraw, line width=1.2pt] (1.55,0.9) -- (0,1.8);
    \draw[amberDraw, line width=1.1pt, dashed, ->] (1.55,0) -- (0.775,0.9);
    \draw[amberDraw, line width=1.1pt, dashed] (0.775,0.9) -- (0,1.8);
    \draw[greenDraw, line width=1.0pt, dotted, ->] (4.6,0) -- (4.6,0.90);

    \fill[redDraw] (0,1.8) circle (2.2pt);

    \node[font=\scriptsize, text=amberDraw, align=left, anchor=west] at (0.08, 2.38)
      {kink $[H']_{\tau_1}$\\(speed $1$)};
    \draw[amberDraw, line width=0.55pt, ->] (0.64, 2.02) -- (0.48, 1.28);

    \node[font=\scriptsize, text=redDraw, align=left, anchor=west] at (1.58, 1.22)
      {jump $[H]_{2\tau_1}$\\(speed $2$)};

    \node[font=\scriptsize, text=greenDraw, anchor=east] at (4.50, 0.34)
      {speed $0$ ($w_0$)};

    \node[draw=blueDraw, rounded corners=2pt, fill=white, font=\scriptsize, text=blueDraw, align=left, anchor=north west] at (2.85, 4.05)
      {\textbf{Boundary readout at $x=0$:}\\[1pt]
       $a(t) = 2w_2(t,0)/m(t)^2$ \ (Thm.~\ref{thm:two-diploid})\\[1pt]
       $a(t) = J_1(t,0)/U_2(t,0)$ \ (Thm.~\ref{thm:var-clock})};
    \draw[blueDraw, line width=0.55pt, ->] (2.85, 3.30) -- (0.14, 3.08);

    \draw[blueDraw, line width=1.6pt] (0,0) -- (6.2,0);
    \node[font=\scriptsize, text=blueDraw, anchor=north] at (3.1, -0.44)
      {Observed inverse Laplace data $w(0,x)$ on $[0, 2T]$};
  \end{scope}
\end{tikzpicture}
\caption{Three-speed causal transport mechanism. \textbf{(a)}~The four-carrier transient chain $(aC + rK)$ transformed by $W = S V$ diagonalizes recombination into speeds $\{0, 1, 2\}$ and localizes the covariance source in state~$2$. \textbf{(b)}~On the causal triangle $\Delta_T$, all three characteristics travel strictly inward toward $x = 0$, enabling causal recovery of $a(t)$ (Theorem~\ref{thm:two-diploid}), joint recovery of $(a(t), \kappa(t))$ (Theorem~\ref{thm:var-clock}), and single-diploid jump/kink extraction (Theorem~\ref{thm:one-diploid}).}
\label{fig:transport}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:two-diploid}]
Suppose two admissible continuous rates $a^{(1)}, a^{(2)} \in [a_{\min}, a_{\max}]$ produce the same marginal mean $m(0)$ and the same three covariance curves $V_i(0, r)$ on a nondegenerate open interval $I \subset [0,\infty)$ (or on any infinite set with an accumulation point in $(0,\infty)$). Analytic continuation on $\RePart(r) > -c$ and Laplace uniqueness imply $w^{(1)}(0, x) = w^{(2)}(0, x)$ for all $x \ge 0$. For arithmetic sampling $\{k r_0\}_{k \ge 1}$ with $r_0 > 0$, substituting $y = e^{-r_0 x} \in (0, 1]$ gives
\[
W_i(0, k r_0) = r_0^{-1}\int_0^1 y^{k-1} w_i\!\left(0, -\frac{1}{r_0}\ln y\right)dy \qquad (k \ge 1);
\]
since $y \mapsto w_i(0, -\frac{1}{r_0}\ln y)$ is bounded and continuous on $(0, 1]$ with limit $0$ at $0$, Weierstrass/Hausdorff moment uniqueness again gives $w^{(1)}(0, x) = w^{(2)}(0, x)$ for all $x \ge 0$.

On $\Delta_T$, $m^{(1)}(t), m^{(2)}(t) \ge \kappa/(a_{\max} + \delta) > 0$ and $w^{(1)}, w^{(2)}$ are uniformly bounded. By~\eqref{eq:boundary-traces}, $a(t) = 2 w_2(t, 0)/m(t)^2$, so $(w(\cdot, 0), m) \mapsto (a, m')$ is Lipschitz on the admissible box. Setting
\[
\Phi(t) := |m^{(1)}(t) - m^{(2)}(t)| + \sup_{0 \le x \le 2(T-t)} \max_i |w_i^{(1)}(t, x) - w_i^{(2)}(t, x)|,
\]
equation~\eqref{eq:inward-transport} and the mean ODE yield $\Phi(t) \le \Phi(0) + C_T \int_0^t \Phi(s)\,ds$. Since $\Phi(0) = 0$, Gr\"onwall's inequality forces $\Phi(t) \equiv 0$ on $[0, T]$, hence $a^{(1)} \equiv a^{(2)}$ on $[0, T]$ for every $T > 0$.
\end{proof}

\section{Simultaneous Recovery of Time-Varying Mutation Rate and Demography (Theorem~\ref{thm:var-clock})}\label{sec:thm2}

A classical obstruction in evolutionary genomics is confounding between temporal variation in effective population size $N_e(t)$ and temporal variation in the mutation rate $\kappa(t)$~\cite{DeWitt21,Deng25}. In known recombination units, the same two-unphased-diploid curves $(V_0, V_1, V_2)$ plus $m(0)$ resolve both functions jointly without external clock calibration.

\subsection{Gauge Elimination and Joint Causal Recovery}\label{subsec:gauge}

Assume $a \in C^1([0,\infty))$ has uniformly bounded derivative, and both $a$ and the shared mutation clock $\kappa$ are continuous, bounded above, and bounded strictly away from zero (with $\delta \equiv 0$ in the linear model or $\delta \equiv \kappa$ in the symmetric two-state model). Define the scalar attenuation factor and gauge-transformed fields
\begin{equation}\label{eq:gauge}
Z(t) := \exp\!\left(-\int_0^t \delta(s)\,ds\right), \qquad U(t, x) := Z(t)^2 w(t, x), \qquad J(t, x) := \partial_x U(t, x).
\end{equation}
Although $Z(t)$ is unknown for $t > 0$, $Z(0) = 1$, so both $U(0, x) = w(0, x)$ and $J(0, x) = \partial_x w(0, x)$ are determined by the observed curves $(V_0, V_1, V_2)$.

\begin{lemma}[Existence and regularity of $\partial_x w$]\label{lem:dx-w}
Under the hypotheses of Theorem~\ref{thm:var-clock} with $a \in C^1_b([0,\infty))$, the delay derivative $\partial_x w$ exists everywhere on $[0,\infty)^2$, is continuous and uniformly bounded, and obeys the exact boundary slope identity
\begin{equation}\label{eq:boundary-slope}
\partial_x w_1(t, 0) = \lim_{x \downarrow 0}\frac{w_1(t, x)}{x} = a(t) w_2(t, 0).
\end{equation}
\end{lemma}

\begin{proof}
Since $a \in C^1_b$ and $m' = (a+\delta)m - \kappa$ is continuous and bounded, both $F(t, x) = E_2(t, x/2) A(t + x/2)$ and $\partial_x F$ are uniformly bounded and continuous with exponential decay in $x$. The first Neumann iterate $(0, G, 0)^\top = \cK(0, 0, F)^\top$ has $x$-derivative
\[
\partial_x G(t, x) = E_1(t, x)\,a(t+x)\,F(t+x, 0) + \int_0^x E_1(t, u)\,a(t+u)\,\partial_x F(t+u, x-u)\,du,
\]
whose endpoint term and integral term are both bounded, continuous, and exponentially decaying in $x$. Because $(0, G, 0)^\top$ and every subsequent iterate $\cK^k(0, 0, F)^\top$ ($k \ge 1$) vanish identically at $x = 0$, differentiation in $x$ commutes with $\cK$ on all iterates $k \ge 1$ with \emph{no} moving-endpoint term. Hence $\partial_x w$ exists, is continuous, and is uniformly bounded by the same weighted contraction $(1/2, 4/5, 2/3)$. Evaluating $\partial_x G(t, 0)$ (and noting that higher iterates vanish at $O(x^2)$ in component $1$) yields~\eqref{eq:boundary-slope}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:var-clock} (Joint variable-clock recovery)]
Multiplying~\eqref{eq:inward-transport} by $Z(t)^2$ (using $\frac{d}{dt} Z(t)^2 = -2\delta(t) Z(t)^2$) cancels the unknown $2\delta(t)$ diagonal term identically and yields the integral characteristic equations for $U$ and---upon differentiating~\eqref{eq:inward-transport} once in $x$, requiring no second derivative of $a$ or $w$---for $J = \partial_x U$:
\begin{equation}\label{eq:UJ-system}
\begin{aligned}
U_i(t, x) &= U_i(0, x + i t) - \int_0^t a(s)(B U)_i(s, x + i(t-s))\,ds, \\
J_i(t, x) &= J_i(0, x + i t) - \int_0^t a(s)(B J)_i(s, x + i(t-s))\,ds.
\end{aligned}
\end{equation}
By~\eqref{eq:boundary-slope}, $J_1(t, 0) = Z(t)^2 \partial_x w_1(t, 0) = a(t) U_2(t, 0)$, where $U_2(t, 0) = Z(t)^2 a(t) m(t)^2/2$ has a uniform strictly positive lower bound on every finite causal triangle $\Delta_T$. Therefore
\begin{equation}\label{eq:a-closure}
a(t) = \frac{J_1(t, 0)}{U_2(t, 0)}
\end{equation}
closes the six-component characteristic system~\eqref{eq:UJ-system} completely independently of $\kappa(t)$ and $\delta(t)$. Supremum-norm Gr\"onwall comparison on $\Delta_T$ uniquely determines $(a, U, J)$ on $[0, T]$ for every $T > 0$.

Now define $R(t) := \sqrt{2 U_2(t, 0)/a(t)} = Z(t) m(t)$. Because $Z, m \in C^1$, $R \in C^1$ satisfies
\begin{equation}\label{eq:R-ode}
R'(t) = Z' m + Z m' = -\delta Z m + Z\big((a+\delta)m - \kappa\big) = a(t) R(t) - \kappa(t) Z(t).
\end{equation}
In the linear model ($\delta \equiv 0$, $Z \equiv 1$), this immediately gives $\kappa(t) = a(t) R(t) - R'(t)$. In the symmetric two-state model ($\delta \equiv \kappa$, so $Z' = -\kappa Z = R' - a R$), integrating from $0$ to $t$ with $Z(0) = 1$ yields
\begin{equation}\label{eq:Z-kappa-recovery}
Z(t) = 1 + R(t) - R(0) - \int_0^t a(s) R(s)\,ds > 0, \qquad \kappa(t) = \frac{a(t) R(t) - R'(t)}{Z(t)}.
\end{equation}
Thus both $a(t)$ and $\kappa(t)$ are uniquely recovered on $[0,\infty)$.
\end{proof}

\subsection{Continuity-Only Recovery of an Unknown Constant Clock}\label{subsec:c0-clock}

When $\kappa > 0$ is an unknown constant ($\delta = 0$ or $\delta = \kappa$) and $a : [0,\infty) \to [a_{\min}, a_{\max}]$ is merely continuous (no differentiability at $t = 0$), $\partial_x w$ need not exist, yet an integral cancellation still identifies $\kappa$. Let $F_0(x) = w_2(0, x)$, $G_0(x) = w_1(0, x)$, $m_0 = m(0)$, $A_0 = F_0(0) = a_0 m_0^2/2$, and $a_0 = 2 A_0/m_0^2$. Because $w_0, w_1 = O(x)$ uniformly in $t$, equation~\eqref{eq:delay-integral} gives $w_2(u, x-u) = F_0(x+u)/E_2(0, u) + O(x^2)$ for $0 \le u \le x$. Since $E_1(0, u)/E_2(0, u) = \exp(-2\int_0^u a)$ (canceling $2\delta u$ identically),
\[
G_0(x) = \int_0^x a(u) e^{-2\int_0^u a} F_0(x+u)\,du + O(x^3).
\]
Substituting $F_0(2u) = e^{-3\int_0^u a - 2\delta u} a(u) m(u)^2/2 + O(u^2)$ together with $e^{-\int_0^u(a+\delta)} m(u) = m_0 - \kappa\int_0^u e^{-\int_0^v(a+\delta)}\,dv$ cancels the remaining $2\delta u$ factor identically and yields
\[
a(u) e^{-2\int_0^u a} = \frac{2 F_0(2u) e^{-\int_0^u a}}{\big[m_0 - \kappa\int_0^u e^{-\int_0^v(a+\delta)}\,dv\big]^2} + O(u^2) = \frac{2}{m_0^2} F_0(2u)\!\left[1 + \left(\frac{2\kappa}{m_0} - a_0\right)u + o(u)\right].
\]
Integrating over $u \in [0, x]$ gives the derivative-free identity
\begin{equation}\label{eq:c0-clock}
\lim_{x \downarrow 0} \frac{G_0(x) - \frac{2}{m_0^2}\int_0^x F_0(2u) F_0(x+u)\,du}{x^2} = \frac{A_0^2}{m_0^2}\left(\frac{2\kappa}{m_0} - a_0\right),
\end{equation}
which uniquely recovers $\kappa$, after which Theorem~\ref{thm:two-diploid} recovers $a(t)$ on $[0,\infty)$. At the constant benchmark $a = \kappa = 1$, $\delta = 0$, we have $F_0(x) = \frac{1}{2} - \frac{3}{4}x + O(x^2)$, $G_0(x) = \frac{1}{2}x - \frac{13}{8}x^2 + O(x^3)$, and $2\int_0^x F_0(2u)F_0(x+u)\,du = \frac{1}{2}x - \frac{15}{8}x^2 + O(x^3)$, confirming the exact limit $+\frac{1}{4} = \frac{(1/2)^2}{1^2}(2 - 1)$.

\section{Single-Diploid Identifiability in the Exact ARG (Theorem~\ref{thm:one-diploid})}\label{sec:thm3}

Now restrict to \emph{one unphased diploid} ($n = 2$ haplotypes), observing only the marginal mean $m(0)$ and the single same-pair covariance curve $V_2(0, r)$ on an open recombination interval. Under the exact Kingman ARG, the inverse Laplace density of $V_2(0, r)$ is the scalar combination
\begin{equation}\label{eq:H-def}
H(x) := w_0(0, x) + 2 w_1(0, x) + w_2(0, x).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:one-diploid}]
Fix right-continuous representatives for positive piecewise-constant rates $a : [0,\infty) \to [a_{\min}, a_{\max}]$ with finitely many jumps $0 < \tau_1 < \dots < \tau_K$ (rates altered at isolated points cannot be identified pointwise), and let $\kappa > 0$ be an unknown constant ($\delta = 0$ or $\delta = \kappa$). Analytic continuation and Laplace uniqueness determine $H(x)$ almost everywhere, hence all one-sided limits and jumps of its piecewise-continuous representative. At $x = 0^+$, $w_0(0,0) = w_1(0,0) = 0$, so $H(0^+) = a(0^+) m(0)^2/2$, determining $a_- := a(0^+) = 2 H(0^+)/m(0)^2$. If $H$ has no jumps on $(0,\infty)$, then $a \equiv a_-$ is constant and $m(0) = \kappa/(a_- + \delta)$ determines $\kappa$.

Otherwise, expand the unique bounded solution of~\eqref{eq:delay-integral} as the uniformly convergent Neumann series $w = \sum_{k=0}^\infty \cK^k(0, 0, F)^\top$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Pure speed-$2$ jump transport.} The direct term $F(t, x) = E_2(t, x/2) A(t + x/2)$ is discontinuous precisely along the speed-$2$ characteristic lines $x = 2(\tau_j - t)$. In the first iterate $(0, G, 0)^\top$,
\begin{equation}\label{eq:G-first-iterate}
G(t, x) = \int_0^x E_1(t, u)\, a(t+u)\, E_2(t+u, (x-u)/2)\, A(t + (x+u)/2)\,du,
\end{equation}
jumps of $a$ or $A$ occur along the fixed cuts $u = \tau_i - t$ and moving cuts $u = 2(\tau_j - t) - x$. Thus $G$ is continuous and uniformly Lipschitz in $x$, with $\partial_x G$ continuous except possibly across three finite families of lines: $x = \tau_j - t$, $x = 2(\tau_j - t)$, and the crossing lines $x = 2\tau_j - \tau_i - t$ ($t < \tau_i < \tau_j$) where a moving cut meets a fixed cut inside $(0, x)$. Because $(0, G, 0)^\top$ and all higher iterates vanish at $x = 0$, applying $\cK$ preserves continuity everywhere and yields uniformly summable weak delay-derivative bounds via the same weighted contraction $(1/2, 4/5, 2/3)$. Consequently, the \emph{only} jump discontinuities of $H(x)$ on $(0,\infty)$ occur at $x = 2\tau_j$, with exact right-minus-left amplitude
\begin{equation}\label{eq:H-jump}
[H]_{2\tau_j} = E_2(0, \tau_j)[A]_{\tau_j} = E_2(0, \tau_j)\frac{m(\tau_j)^2}{2}[a]_{\tau_j}.
\end{equation}

\item \emph{Speed-$1$ derivative kink at the earliest change $\tau := \tau_1$.} Every extra crossing line $x = 2\tau_j - \tau_i - t$ ($t < \tau_i < \tau_j$) has speed $1$ and satisfies $2\tau_j - \tau_i > \tau_j > \tau_1$ at $t = 0$, lying strictly above the earliest kink $x = \tau$. Applying $\cK$ to $(0, G, 0)^\top$ yields components $0$ and $2$ whose weak $x$-derivatives are given by applying $\cK$ to $\partial_x G$ (no moving-endpoint term since $G(t, 0) = 0$); by transversality of the speed-$0$ and speed-$2$ integration paths to all speed-$1$ lines and dominated convergence, these derivatives are continuous away from $x = 2(\tau_j - t)$, and all iterates $k \ge 3$ have continuous $x$-derivatives for all $x > 0$. Moreover, $F(0, x)$ is smooth at $x = \tau$ (since $\tau/2 < \tau$). Hence \emph{only $2 G(0, x)$ contributes to $[H']_\tau$}. Splitting~\eqref{eq:G-first-iterate} at $x = \tau + h$ ($h \downarrow 0$) into $[0, \tau - h]$, $[\tau - h, \tau]$ (where $a(u) = a_-$ while $(x+u)/2 > \tau$ gives $A_+$), and $[\tau, \tau+h]$ (where both $a_+$ and $A_+$ enter) yields
\[
[\partial_x G]_\tau = E_1(0, \tau)\big[a_-(A_+ - A_-) + (a_+ A_+ - a_- A_-)\big] = E_1(0, \tau)(a_+ + 2a_-)[A]_\tau,
\]
using $A_\pm / a_\pm = m(\tau)^2/2$ by continuity of $m$. Multiplying by $2$ gives
\begin{equation}\label{eq:H-kink}
[H']_\tau = 2 E_1(0, \tau)(a_+ + 2a_-)[A]_\tau.
\end{equation}

\item \emph{Exact clock cancellation and recursive recovery.} Dividing~\eqref{eq:H-kink} by $2[H]_{2\tau}$ cancels $[A]_\tau$ and $2\delta \tau$ identically ($E_1(0, \tau)/E_2(0, \tau) = e^{-2 a_- \tau}$), giving the clock-invariant recovery of the post-jump rate $a_+ := a(\tau^+)$:
\begin{equation}\label{eq:a-plus-recovery}
a_+ = e^{2 a_- \tau}\frac{[H']_\tau}{2[H]_{2\tau}} - 2 a_-.
\end{equation}
Equation~\eqref{eq:H-jump} then fixes the positive number $e^{-(a_- + \delta)\tau} m(\tau) = \sqrt{2 e^{a_- \tau} [H]_{2\tau} / (a_+ - a_-)}$, which equals $m(0) - \kappa\int_0^\tau e^{-(a_- + \delta)v}\,dv$. The subtracted term is strictly increasing in $\kappa$ for both $\delta = 0$ ($\kappa(1 - e^{-a_- \tau})/a_-$) and $\delta = \kappa$ ($\frac{\kappa}{a_- + \kappa}(1 - e^{-(a_- + \kappa)\tau})$), uniquely identifying $\kappa$. With $(\kappa, \delta)$ determined, propagating $m(t)$ forward across each recovered epoch and applying~\eqref{eq:H-jump} recursively determines every subsequent jump $(\tau_j, a(\tau_j^+))$ on $[0,\infty)$. \qedhere
\end{enumerate}
\end{proof}

\section{Exact Structural Separation Between Original Pairwise SMC and the Exact ARG (Theorem~\ref{thm:smc-arg})}\label{sec:thm4}

Under McVean and Cardin's~\cite{McVean05} original two-locus sequentially Markov coalescent (SMC, as formalized in Wilton, Carmi, and Hobolth~\cite[\S2.1, Fig.~2]{Wilton15}), recombination on the two linked lineages (total rate $2r$) exits irreversibly into independent marginal coalescences with zero residual covariance.

\subsection{Known-Clock One-Diploid Uniqueness Under Original Pairwise SMC}\label{subsec:smc-known}

Repeating Section~\ref{subsec:triangular} with irreversible recombination exit at rate $2r$ yields $V_t^{\mathrm{SMC}} - (a + 2r + 2\delta) V^{\mathrm{SMC}} + a m^2 = 0$. Multiplying by the integrating factor $p(t) e^{-(2r + 2\delta)t}$ ($p(t) = \exp(-\int_0^t a)$) gives the exact Laplace identity
\begin{equation}\label{eq:smc-laplace}
V^{\mathrm{SMC}}(0, r) = \int_0^\infty e^{-2 r s}\, f_{\mathrm{SMC}}(s)\,ds, \qquad f_{\mathrm{SMC}}(s) := p(s)\, e^{-2\delta s}\, a(s)\, m(s)^2.
\end{equation}
At $a = \kappa = 1$, $\delta = 0$, equation~\eqref{eq:smc-laplace} gives $V^{\mathrm{SMC}}(0, r) = (2r+1)^{-1}$. For known constant $(\kappa, \delta)$, analytic continuation and Laplace uniqueness recover $f_{\mathrm{SMC}}(s)$ on $[0,\infty)$. Setting $P(s) := p(s) e^{-\delta s} m(s) > 0$ and $q(s) := 1/p(s) \ge 1$ yields $P(0) = m(0)$, $q(0) = 1$, and the time-dependent two-dimensional initial-value problem
\begin{equation}\label{eq:smc-ode}
P'(s) = -\frac{\kappa e^{-\delta s}}{q(s)}, \qquad q'(s) = \frac{f_{\mathrm{SMC}}(s)}{P(s)^2}, \qquad a(s) = \frac{f_{\mathrm{SMC}}(s)}{q(s) P(s)^2}.
\end{equation}
On every finite interval $[0, T]$, admissible bounded positive rates keep $(P(s), q(s))$ inside a compact subset of the open positive quadrant $\{(P, q) : P > 0, q > 0\}$ where the right-hand side of~\eqref{eq:smc-ode} is locally Lipschitz (though not globally Lipschitz as $P \to 0$). Picard--Lindel\"of uniqueness therefore determines $a(s)$ uniquely on $[0,\infty)$.

\subsection{Unknown-Clock Conserved-Orbit Ambiguity in SMC and Same-Sample Separation by the Exact ARG}\label{subsec:smc-separation}

When the constant \emph{linear} mutation rate $\kappa > 0$ ($\delta = 0$) is unknown, original pairwise SMC admits a smooth one-parameter non-identifiability family, whereas the exact Kingman ARG separates that exact same family on the exact same single-pair observable (Figure~\ref{fig:smc-vs-arg}).

\begin{figure}[p]
\centering
\includegraphics[width=0.98\textwidth]{fig2_smc_vs_arg.pdf}
\caption{Exact structural separation between McVean and Cardin's~\cite{McVean05} original pairwise SMC and the exact Kingman ARG (Theorem~\ref{thm:smc-arg} and Section~\ref{subsec:verif-smc}). \textbf{(a)}~Smooth periodic conserved orbits of~\eqref{eq:lv-ode} in logarithmic coordinates $(\ln X, \ln v)$ for $c \in \{0.5, 1.0, 1.5, 2.0\}$. \textbf{(b)}~Every orbit produces the identical curve $V^{\mathrm{SMC}}(0, r) = (2r+1)^{-1}$ under original pairwise SMC (dashed curve and open squares), whereas the exact Kingman ARG separates the same family strictly on $V_2(0, r)$ (solid curves; filled circles show $1.5 \times 10^6$-replicate GPU Monte Carlo on the $60$-step piecewise orbit approximation of Section~\ref{subsec:verif-mc}, $\pm 2\,\mathrm{SE}$, whose small upward shift at $c = 2.0$ matches the exact step-profile expectation within $1.14\sigma$).}
\label{fig:smc-vs-arg}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:smc-arg} (SMC ambiguity and exact ARG separation)]
For every $c > 0$, solve the planar ODE
\begin{equation}\label{eq:lv-ode}
X'(t) = X(t)\big(1 - v(t)\big), \qquad v'(t) = v(t)^2\left(1 - \frac{1}{X(t)}\right), \qquad X(0) = v(0) = c.
\end{equation}
Differentiating $\cE(X, v) := \ln X + 1/X + \ln v + 1/v$ gives $\frac{d\cE}{dt} = (1 - 1/X)(1 - v) + (v - 1)(1 - 1/X) \equiv 0$. In logarithmic coordinates $(x, y) = (\ln X, \ln v) \in \RR^2$, the conserved energy $\tilde{\cE}(x, y) = x + e^{-x} + y + e^{-y}$ has strictly positive definite Hessian $\diag(e^{-x}, e^{-y})$ everywhere on $\RR^2$ and is coercive with unique global minimum at $(0, 0)$. Hence for every $c \neq 1$, the trajectory stays on a smooth compact closed orbit strictly bounded above and away from zero on which the vector field never vanishes (yielding a smooth periodic orbit, and the constant equilibrium $(1, 1)$ at $c = 1$). Setting
\begin{equation}\label{eq:lv-family}
\kappa_c = c, \qquad a_c(t) = \frac{v(t)}{X(t)}, \qquad p_c(t) = \frac{X(t) v(t)}{c^2} e^{-t}, \qquad m_c(t) = \frac{c}{v(t)}
\end{equation}
yields smooth, strictly positive, uniformly bounded rates with $a_c'(0) = 2(c - 1) \neq 0$ for $c \neq 1$, satisfying $p_c(0) = m_c(0) = 1$, $p_c' = -a_c p_c$, $m_c' = a_c m_c - c$, $p_c(t) m_c(t) \to 0$, and \emph{identically}
\[
p_c(t)\, a_c(t)\, m_c(t)^2 \equiv e^{-t} \quad \forall\, t \ge 0
\implies
V_c^{\mathrm{SMC}}(0, r) \equiv \frac{1}{2r + 1} \quad \forall\, r \ge 0.
\]

Now evaluate the \emph{exact same single-pair observable} $(m(0), V_2(0, r))$ for the \emph{exact same smooth family} $(a_c, \kappa_c)$ under the \emph{exact Kingman ARG}. Here $A_c(t) = a_c(t) m_c(t)^2 / 2 = e^{-t} / (2 p_c(t))$ satisfies $A_c(0) = 1/2$ and $A_c'(0) = 0$ along the entire family, so $\partial_x w_{2,c}(0, 0) = -3/4$ and $\partial_x w_{1,c}(0, 0) = 1/2$ are independent of $c$. In the zero-speed coordinate---where backward-time relinking ($1 \to 2$) couples trajectories back into the linked reward state---equation~\eqref{eq:delay-integral} gives
\[
\partial_x w_{0,c}(0, 0) = 4 \int_0^\infty p_c(t)^2 a_c(t)\, \partial_x w_{1,c}(t, 0)\,dt = 2 \int_0^\infty e^{-t} p_c(t) a_c(t)^2\,dt.
\]
Linearizing~\eqref{eq:lv-ode} at $c = 1$ gives $\partial_c X|_{c=1} = \cos t - \sin t$ and $\partial_c v|_{c=1} = \cos t + \sin t$, hence $\partial_c a|_{c=1} = 2\sin t$ and $\partial_c (e^t p)|_{c=1} = 2(\cos t - 1)$, uniformly dominated by $|X - 1| + |v - 1| \le C|c - 1|$ via the quadratic minimum of $\tilde{\cE}$. Differentiating under the integral yields
\begin{equation}\label{eq:six-fifths}
\left.\frac{\partial}{\partial c} H_c'(0^+)\right|_{c=1} = 2\int_0^\infty e^{-2t}\big[4\sin t + 2(\cos t - 1)\big]\,dt = 2\!\left(\frac{4}{5} - \frac{1}{5}\right) = \frac{6}{5} \neq 0.
\end{equation}
Because $H_c(x) = H_c(0^+) + H_c'(0^+) x + o(x)$ with uniform exponential tails, substituting $y = rx$ in $V_{2,c}^{\mathrm{ARG}}(0, r) = \int_0^\infty e^{-rx} H_c(x)\,dx$ gives the large-$r$ expansion $V_{2,c}^{\mathrm{ARG}}(0, r) = H_c(0^+)/r + H_c'(0^+)/r^2 + o(r^{-2})$. Thus $V_{2,c}^{\mathrm{ARG}}(0, r)$ differs from the baseline $(r+9)/(2r^2+13r+9)$ for every $c \neq 1$ sufficiently close to $1$, proving strict same-sample, same-history separation between the exact Kingman ARG and McVean and Cardin's~\cite{McVean05} original pairwise SMC.
\end{proof}

\section{Universal Single-Locus First- and Second-Moment Impossibility Across All Sample Sizes (Theorem~\ref{thm:single-locus})}\label{sec:thm5}

In coalescent time $s = \int_0^t a(u)\,du$, write $F(s) := dt/ds = 1/a(t(s))$ and $b_k := \binom{k}{2} = k(k-1)/2$ for $k \ge 2$. For a finite sample of size $n \ge 2$ at a single non-recombining locus, let $K_s \in \{1, \dots, n\}$ denote the number of extant ancestral lineages at coalescent time $s$. Conditional on the ranked merger sequence (which is independent of holding times under Kingman's coalescent), every branch length is a linear combination of the calendar-time holding integrals $\int_0^\infty F(s)\mathbf{1}\{K_s = k\}\,ds$ ($2 \le k \le n$). For $0 < s < t$, the joint occupancy probability is $\PP(K_s = k,\, K_t = l) = P_{n,k}(s) P_{k,l}(t-s)$ with $n \ge k \ge l \ge 2$. Because the pure-death rates $\{b_m\}_{m=2}^n$ are strictly increasing and simple, $P_{n,k}(s)$ is a finite linear combination of $\{e^{-b_i s} : k \le i \le n\}$ and $P_{k,l}(t-s)$ is a finite linear combination of $\{e^{-b_j(t-s)} : l \le j \le k\}$, forcing $i \ge j \ge 2$ in every term. Consequently, every single-locus branch-length first moment and every product moment (and hence every expected SFS entry and every entry of the unconditioned infinite-sites SFS covariance matrix, subtracting products of means and including Poisson diagonal terms; cf.~\cite{Zivkovic08}) is a finite linear combination of the Laplace values $\cL[F](b_j) = \int_0^\infty e^{-b_j s} F(s)\,ds$ ($j \ge 2$) and the ordered bilinear integrals
\begin{equation}\label{eq:bilinear-I}
I_{i,j}[F] := \iint_{0 < s < t} e^{-b_i s - b_j(t-s)} F(s) F(t)\,ds\,dt \qquad (i \ge j \ge 2).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:single-locus}]
Consider the pair $F_\pm(s) := 1 + \eta e^{-2s} \pm \varepsilon G(s)$ ($\eta > 0$ small, then $\varepsilon > 0$ sufficiently small), where $G \in C_c^\infty((0,\infty))$ is a nonzero smooth compactly supported perturbation whose Laplace transform $\widehat{G}(\lambda) = \int_0^\infty e^{-\lambda s} G(s)\,ds$ vanishes to order \emph{at least two} on the \emph{distinct} union
\[
\cZ := \{b_j,\; b_j + 2 : j \ge 2\} = \{1, 3, 5, 6, 8, 10, 12, \dots\},
\]
has a \emph{single} simple zero at $\lambda = 0$, and satisfies $\widehat{G}(2) > 0$. Because $b_j = j(j-1)/2 \in \{1, 3, 6, 10, \dots\}$, neither $b_j$ nor $b_j + 2$ ever equals $2$, leaving $\lambda = 2 \notin \cZ$.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Explicit existence of $G$.} Enumerate the distinct elements of $\cZ$ in ascending order as $\{\alpha_k\}_{k=1}^\infty$ (noting $\alpha_k \asymp k^2$, so $D := \sum_{k=1}^\infty d_k < \infty$ for $d_k := 3\log(k+1)/\alpha_k$). Because $\sum_{k=1}^\infty (k+1)^{-3} < \infty$, the centered convolution product $\nu := \bigast_{k=1}^\infty (\delta_0 - e^{-\alpha_k d_k}\delta_{-d_k})^{*2}$ converges in total variation norm to a finite signed measure supported on $[-2D, 0]$. Defining $\mu := \delta_{2D} * \nu$ yields a finite signed measure supported on $[0, 2D]$ whose Laplace transform at every nonnegative real $z \notin \cZ$ is
\[
\widehat{\mu}(z) = e^{-2zD}\prod_{k=1}^\infty \big(1 - (k+1)^{-3} e^{z d_k}\big)^2 > 0,
\]
having no other real zeros while vanishing to exact order two at every $\alpha_k \in \cZ$ (complex zeros recur vertically). Convolving $\mu$ with the derivative of a nonzero nonnegative smooth bump $\varphi \in C_c^\infty((0, \eta_0))$ multiplies the Laplace transform by $z\widehat{\varphi}(z)$---inserting a single simple zero at $z = 0$ while keeping $\widehat{G}(2) > 0$---and produces a nonzero $G \in C_c^\infty([s_1, s_2])$ with $0 < s_1 < s_2 < \infty$.

\item \emph{Exact agreement of all single-locus first and second moments across all $n \ge 2$.} For fixed $\eta > 0$, $(1 + \eta e^{-2s})' = -2\eta e^{-2s} \le -2\eta e^{-2s_2} < 0$ on $[s_1, s_2]$, so choosing $\varepsilon > 0$ small ensures both $F_+$ and $F_-$ are smooth, strictly positive, strictly decreasing, and bounded above and away from zero. Since $\widehat{G}(0) = 0$, the calendar-time maps $t_\pm(s) = \int_0^s F_\pm$ coincide outside $[s_1, s_2]$, so $a_+(t)$ and $a_-(t)$ differ as functions inside a compact calendar-time interval and agree identically outside it. Since $\widehat{G}(b_j) = 0$, all first moments agree. In $I_{i,j}[F_+] - I_{i,j}[F_-]$ from~\eqref{eq:bilinear-I}, the quadratic $\varepsilon^2$ terms cancel identically; integrating the unperturbed later variable ($t \in (s,\infty)$) evaluates $\widehat{G}$ at $b_i$ and $b_i + 2$, while integrating the unperturbed earlier variable ($s \in (0, t)$) produces denominators $b_i - b_j$ and $b_i - b_j + 2$ ($i \ge j$). Only $b_i = b_j$ can vanish (never $b_i - b_j + 2 \ge 2$), introducing at most the single derivative $\widehat{G}'(b_j)$ alongside evaluations of $\widehat{G}$ at $b_j, b_i, b_i + 2 \in \cZ$. Because $\widehat{G}$ has double zeros throughout $\cZ$, every first and second single-locus moment agrees identically for all $n \ge 2$.

\item \emph{Analytic separation on the single same-pair curve $V_2(r)$ alone.} Under the linear unit-clock model ($\kappa = 1, \delta = 0$), let $U_F(s) := \int_s^\infty e^{s-v} F(v)\,dv$. Since $G$ vanishes near $0$ and $\widehat{G}(1) = 0$, $F_+$ and $F_-$ share identical marginal mean, local rates, and all local derivatives at $t = 0$. In the inverse delay density $H = w_0 + 2w_1 + w_2$ of $V_2(0, r)$, the quantities $H(0^+)$, $\partial_x w_1(0, 0)$, and $\partial_x w_2(0, 0)$ coincide identically, leaving only $\partial_x w_0(0, 0) = 2\int_0^\infty p(t)^2 a(t)^3 m(t)^2\,dt$. Changing to coalescent time ($dt = F\,ds$, $p = e^{-s}$, $a = 1/F$, $m = U_F$) gives
\[
J(F) := \partial_x w_0(0, 0) = 2\int_0^\infty e^{-2s}\left(\frac{U_F(s)}{F(s)}\right)^2 ds.
\]
At $F \equiv 1$ ($U_1 \equiv 1$), differentiating in direction $G$ and integrating $0 \le s \le v$ in $\int_0^\infty e^{-2s} U_G(s)\,ds = \widehat{G}(1) - \widehat{G}(2)$ yields
\[
DJ(1)[G] = 4\int_0^\infty e^{-2s}\big[U_G(s) - G(s)\big]\,ds = 4\big[\widehat{G}(1) - 2\widehat{G}(2)\big] = -8\widehat{G}(2) < 0.
\]
Normalize $\|G\|_\infty = 1$ with $\gamma := \widehat{G}(2) > 0$. Whenever $\|F - 1\|_\infty \le d \le 1/4$, we have $\|U_F - 1\|_\infty \le d$, $\|U_G\|_\infty \le 1$, and
\[
DJ(F)[G] = 4\int_0^\infty e^{-2s}\left(\frac{U_F U_G}{F^2} - \frac{U_F^2 G}{F^3}\right)ds.
\]
On $[3/4, 5/4]^2$, the partial derivatives satisfy $|\partial_u(u/f^2)| + |\partial_f(u/f^2)| \le 16/9 + 160/27 < 8$ and $|\partial_u(u^2/f^3)| + |\partial_f(u^2/f^3)| \le 160/27 + 400/27 < 21$, so multiplying by $\int_0^\infty 4 e^{-2s}\,ds = 2$ gives $|DJ(F)[G] - DJ(1)[G]| \le 58 d \le 80 d$. Taking $\eta \le \gamma/80$ and $0 < \varepsilon \le \eta$ with $\varepsilon\|G'\|_\infty < 2\eta e^{-2s_2}$ guarantees $80 d \le 80(\eta + \varepsilon) \le 2\gamma$, whence $DJ(F)[G] \le -6\gamma$ on the segment $[F_-, F_+]$ and
\[
J(F_-) - J(F_+) \ge 12\,\varepsilon\,\gamma > 0.
\]
Thus $V_2^{(F_+)}(0, r)$ and $V_2^{(F_-)}(0, r)$ differ at order $r^{-2}$ as $r \to \infty$ and hence cannot coincide on any nondegenerate open interval by analytic continuation, even though they agree at $r = 0$. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Sign changes versus individual monotonicity]\label{rem:descartes}
By generalized Descartes' rule of signs for Laplace transforms~\cite[\S2.6]{Bhaskar14}, the perturbation $G$ must change sign infinitely often on $[s_1, s_2]$, while both individual histories $F_\pm = 1 + \eta e^{-2s} \pm \varepsilon G$ remain strictly monotone decreasing. Individual monotonicity therefore does not bound sign changes of a difference, isolating precisely what even a single linked pair resolves beyond all single-locus first and second moments.
\end{remark}

\section{Sharp Two-Sided Minimax Reconstruction Error on Bounded Recombination Intervals (Theorem~\ref{thm:minimax})}\label{sec:thm6}

Fix an integer $s \ge 1$, horizon $T > 0$, nondegenerate bounded interval $I = [r_{\min}, r_{\max}] \subset [0,\infty)$, known constant $(\kappa,\delta)$ with $\kappa > 0$ and $\delta \ge 0$ (in either observation model), and the regularity class (with $\|a\|_{C^s} := \max_{0 \le k \le s} \|a^{(k)}\|_\infty$)
\[
\cA_{s,T}(a_{\min}, a_{\max}, H) := \big\{a \in C^s([0,\infty)) : a_{\min} \le a(t) \le a_{\max},\; \|a\|_{C^s} \le H,\; a(t) = a_* \text{ for } t \ge T\big\},
\]
with unknown tail constant $a_* \in [a_{\min}, a_{\max}]$. For the lower bounds, assume $\cA_{s,T}$ contains an interior constant rate $a_0$ satisfying strict margins $a_{\min} < a_0 < a_{\max}$ and $\|a_0\|_{C^s} < H$. Given the $M$ equally spaced points $r_j = r_{\min} + (j - 1)(r_{\max} - r_{\min})/(M - 1)$ ($j = 1, \dots, M$) in $I$ and worst-case deterministic per-coordinate observation errors $|\tilde{m}_0 - m(0)| \le \varepsilon$, $|\tilde{V}_i(r_j) - V_i(0, r_j)| \le \varepsilon$, define the deterministic minimax risk
\[
\cR(M, \varepsilon) := \inf_{\hat{a}} \sup_{a \in \cA_{s,T}} \sup_{\mathrm{err} \le \varepsilon} \|\hat{a} - a\|_{L^\infty([0, T])}.
\]
Theorem~\ref{thm:minimax} asserts that for all sufficiently large $M$ and sufficiently small $\varepsilon > 0$ (with $L = \log(1/\varepsilon)$),
\begin{equation}\label{eq:minimax-rate}
c_1 \max\!\left\{M^{-s},\; \left(\frac{\log L}{L}\right)^s\right\}
\;\le\;
\cR(M, \varepsilon)
\;\le\;
c_2 \max\!\left\{M^{-s},\; \left(\frac{\log L}{L}\right)^s\right\}
\end{equation}
for positive constants $c_1, c_2$ depending only on $(s, T, I, a_{\min}, a_{\max}, H, \kappa, \delta)$. At $\varepsilon = 0$ only $M^{-s}$ remains; on the full noisy interval $I$ only $(\log L / L)^s$ remains. Unlike Terhorst and Song~\cite{Terhorst15}, which studies statistical minimax rates in sample size for the single-locus SFS, equation~\eqref{eq:minimax-rate} governs deterministic worst-case error on expectation curves over a recombination-distance grid.

\subsection{Upper Bound via Rational-Tail Entire Continuation, Delay-Derivative Decay, and Spherical Jackson Kernel}\label{subsec:minimax-upper}
\mbox{}\par\smallskip\noindent\textbf{Step 1: Rational tail and entire continuation.} At $t = T$, equation~\eqref{eq:W-ode} gives $W(T, r) = (r D + 2\delta I - a_* B)^{-1} a_* m_*^2 e_2$ with $m_* = \kappa/(a_* + \delta)$. The denominator $p_*(r) := \det(r D + 2\delta I - a_* B)$ is quadratic in $r$ with leading coefficient $2(2a_* + 2\delta) > 0$. After the diagonal similarity $\tilde{B} = \diag(q)^{-1} B \diag(q)$ (diagonal $(-2, -5, -3)$, off-diagonal row sums $(1, 4, 2)$), Gershgorin's theorem gives strict diagonal dominance of $r D + 2\delta I - a_* \tilde{B}$ throughout $\RePart(r) > -a_{\min}/2$ (row $0$: $2a_* + 2\delta > a_*$; row $1$: $\RePart(r) + 5a_* > 4.5 a_* > 4a_*$; row $2$: $2\RePart(r) + 3a_* > 2a_*$), so all roots of $p_*$ lie uniformly in $\RePart(r) \le -a_{\min}/2$ and $p_*(r)$ is bounded below uniformly on $\RePart(r) \ge -a_{\min}/4$ (in particular on $r \ge 0$). On $[0, T]$, equation~\eqref{eq:W-ode} is affine in $r$ with $r$-independent source; multiplying by $p_*$ yields polynomial terminal data and source, so Picard iteration and Gr\"onwall show that $p_*(r) W(0, r)$ is an \emph{entire function of exponential type} satisfying $|p_*(z) W(0, z)| \le C e^{C|z|}$ on $\CC$. For any two models $a^{(1)}, a^{(2)} \in \cA_{s,T}$ feasible for the same $\varepsilon$-noisy grid data,
\[
F(r) := p_{*,1}(r) p_{*,2}(r)\big(W_i^{(1)}(0, r) - W_i^{(2)}(0, r)\big)
\]
is entire with $|F(z)| \le C e^{C|z|}$ and $|F(r_j)| \le C\varepsilon$ at all $M$ grid points.

\needspace{5\baselineskip}
\medskip\noindent\textbf{Step 2: Uniform exponential decay and corner compatibility of delay derivatives.}

\begin{lemma}[Uniform $C^s$ delay regularity and exponential decay]\label{lem:delay-cs}
There exist positive constants $c = a_{\min}/4$ and $C_s$ depending only on $(s, T, a_{\min}, a_{\max}, H, \kappa, \delta)$ such that for every $a \in \cA_{s,T}$, the delay density $w(0, x)$ is $s$-times continuously differentiable on $[0,\infty)$ (right derivatives at $x = 0$) and satisfies $|\partial_x^j w_i(0, x)| \le C_s e^{-c x}$ for all $0 \le j \le s$, $i \in \{0, 1, 2\}$, and $x \ge 0$. Consequently, for fixed $h > 0$ with $c/h > s$, the mapped densities $f_i(y) := w_i(0, -\frac{1}{h}\ln y)$ extend to $C^s([0, 1])$ with uniformly bounded $C^s([0, 1])$ norms and exact power moments $\int_0^1 y^k f_i(y)\,dy = h W_i(0, (k+1)h)$.
\end{lemma}

\begin{proof}
First, at $t = T$, all poles of $W(T, r)$ lie in a uniform compact subset of $\RePart(r) \le -a_{\min}/2$. Integrating $W(T, r) r^j e^{rx}/(2\pi i)$ over a fixed closed contour $\Gamma \subset \{\RePart(r) \le -c\}$ ($c = a_{\min}/4$) enclosing all poles (handling coinciding poles uniformly without partial-fraction blowup) gives $w(T, \cdot) \in C^\infty([0,\infty))$ with $|\partial_x^j w_i(T, x)| \le C_0 e^{-cx}$ for all $0 \le j \le s$. Because~\eqref{eq:W-ode} holds with constant $a_*$ on $[T,\infty)$ and row~$0$ of $B$ in~\eqref{eq:B-matrix} has entries $(B_{00}, B_{01}, B_{02}) = (-2, 4, 0)$, the traces $\partial_x^j w(T, 0)$ satisfy the exact constant-coefficient identities
\[
i\,\partial_x^{j+1} w_i(T, 0) = \big[(a_* B - 2\delta I)\partial_x^j w(T, 0)\big]_i \quad (i \in \{1, 2\}),
\qquad
(2a_* + 2\delta)\partial_x^j w_0(T, 0) = 4a_*\,\partial_x^j w_1(T, 0).
\]

Second, define candidate boundary traces $g^{(j)} : [0, T] \to \RR^3$ recursively for $0 \le j \le s$: at $j = 0$, set $g_0^{(0)}(t) \equiv 0$, $g_1^{(0)}(t) \equiv 0$, and $g_2^{(0)}(t) := a(t) m(t)^2/2$. Having defined $g^{(j)} \in C^{s-j}([0, T])$, for $j < s$ set
\[
g_i^{(j+1)}(t) := \frac{1}{i}\!\left(\frac{d}{dt} g_i^{(j)}(t) + \big[(a(t) B - 2\delta I) g^{(j)}(t)\big]_i\right) \qquad (i \in \{1, 2\}),
\]
and (using row~$0$ of $B$: $B_{00} = -2$, $B_{01} = 4$, $B_{02} = 0$) define $g_0^{(j+1)}(t)$ as the unique solution on $[0, T]$ of the terminal scalar linear ODE
\[
\frac{d}{dt} g_0^{(j+1)}(t) = (2a(t) + 2\delta) g_0^{(j+1)}(t) - 4a(t) g_1^{(j+1)}(t), \qquad g_0^{(j+1)}(T) = \partial_x^{j+1} w_0(T, 0).
\]
Because $a \in C^s([0,\infty))$ is constant on $[T,\infty)$, $a^{(k)}(T^-) = 0$ for all $1 \le k \le s$. From $m'(t) = (a(t)+\delta)m(t) - \kappa$ and $m(t) \equiv m_*$ on $[T,\infty)$, differentiating $k - 1$ times yields $m^{(k)}(T^-) = 0$ for all $1 \le k \le s$. By induction on $j$, every $g_i^{(j)} \in C^{s-j}([0, T])$ has uniformly bounded $C^{s-j}$ norm, satisfies $\frac{d^k}{dt^k} g_i^{(j)}(T^-) = 0$ for $1 \le k \le s - j$, and satisfies \emph{exact corner compatibility} $g_i^{(j)}(T) = \partial_x^j w_i(T, 0)$ for all $0 \le j \le s$ and $i \in \{0, 1, 2\}$.

Third, for each $0 \le j \le s$, consider the backward-in-$t$ integral transport problem on $[0, T] \times [0,\infty)$:
\begin{align*}
v_i^{(j)}(t, x) &= \partial_x^j w_i(T, x - i(T-t)) + \int_t^T \big[(a B - 2\delta I) v^{(j)}\big]_i(\tau, x - i(\tau-t))\,d\tau,
&& x \ge i(T-t), \\
v_i^{(j)}(t, x) &= g_i^{(j)}(t + x/i) + \int_t^{t+x/i} \big[(a B - 2\delta I) v^{(j)}\big]_i(\tau, x - i(\tau-t))\,d\tau,
&& 0 \le x < i(T-t)
\end{align*}
for $i \in \{1, 2\}$ (and the first branch alone for $i = 0$, where $x \ge 0$ holds everywhere).
By exact corner compatibility $g_i^{(j)}(T) = \partial_x^j w_i(T, 0)$, the two branches agree continuously along the corner characteristics $x = i(T - t)$, so Picard iteration in the weighted norm $\|v\|_{c,T} := \sup_{t \in [0,T], x \ge 0} e^{cx}\max_i |v_i(t, x)|$ converges to a unique bounded continuous solution $v^{(j)}$. Along any backward segment of length $h \le T - t$, $e^{cx}/e^{c(x-ih)} = e^{ich} \le e^{2cT}$, so setting $\Phi_j(t) := \sup_{x \ge 0} e^{cx}\max_i |v_i^{(j)}(t, x)|$ gives $\Phi_j(t) \le C_j' + C'' \int_t^T \Phi_j(\tau)\,d\tau$, and backward Gr\"onwall yields $\Phi_j(t) \le C_j$ uniformly over $\cA_{s,T}$.

Finally, we verify $v^{(j)} = \partial_x^j w$ directly in integral form by induction on $j$ (without differentiating $v^{(j)}$). For $j = 0$, $v^{(0)} = w$ by uniqueness of~\eqref{eq:inward-transport}. Assuming $v^{(j-1)} = \partial_x^{j-1} w$ for some $1 \le j \le s$, set $\tilde{v}_i(t, x) := g_i^{(j-1)}(t) + \int_0^x v_i^{(j)}(t, y)\,dy$. Integrating the backward integral equation for $v^{(j)}(t, y)$ over $y \in [0, x]$ and applying Fubini's theorem along the characteristic shift $z = y - i(\tau - t)$ transforms the inner $y$-integral directly into $\tilde{v}(\tau, \cdot) - g^{(j-1)}(\tau)$ (with the boundary integral along $y = i(\tau - t)$ for $i \in \{1, 2\}$ and the $y$-independent term for $i = 0$ canceling the $g_i^{(j)}$ terms identically via $\frac{d}{dt} g_i^{(j-1)} = i g_i^{(j)} - [(a B - 2\delta I) g^{(j-1)}]_i$ and $\frac{d}{dt} g_0^{(j-1)} = -[(a B - 2\delta I) g^{(j-1)}]_0$). Thus $\tilde{v}$ satisfies the exact order-$(j-1)$ backward integral transport equation with identical terminal data $\tilde{v}(T, x) = g^{(j-1)}(T) + \int_0^x \partial_y^j w(T, y)\,dy = \partial_x^{j-1} w(T, x)$ and identical boundary data $g^{(j-1)}(t)$ at $x = 0$. By uniqueness at order $j - 1$, $\tilde{v} \equiv v^{(j-1)} = \partial_x^{j-1} w$, proving $\partial_x^j w = v^{(j)}$ exists, is continuous, and obeys $|\partial_x^j w_i(0, x)| \le C_j e^{-cx}$. By the chain rule ($y\frac{d}{dy} f_i(y) = -\frac{1}{h}(\partial_x w_i)(0, -\frac{1}{h}\ln y)$), for $1 \le m \le s$ we have $|f_i^{(m)}(y)| \le C_m' y^{c/h - m}$, which extends continuously to $0$ at $y = 0$ whenever $c/h > s$.
\end{proof}

\medskip\noindent\textbf{Step 3: Lagrange extrapolation of moments.} Given any fixed exponent $A > 0$ and large integer $n$, select $d = \lceil K n \rceil$ grid points spaced at least $c_I/d$ (feasible whenever $M \ge 2d$). On $r \in [0, h(n+1)]$, Lagrange cardinal denominators are at least $(c_I/d)^{d-1} j!(d-1-j)!$ and numerators are at most $(C n)^{d-1}$, while integrating the analytic interpolation remainder over $|z| = \Lambda n$ (choosing $\Lambda$ large so nodal ratios decay geometrically, then $K$ large to overcome $e^{C\Lambda n}$ and $e^{An}$) yields
\begin{equation}\label{eq:lagrange-extrap}
\sup_{0 \le r \le h(n+1)} |F(r)| \le C \varepsilon e^{C_K n \log n} + C e^{-A n}.
\end{equation}
Dividing by $p_{*,1}(r) p_{*,2}(r)$ bounds $\max_{0 \le k \le n} \big|\int_0^1 y^k \Delta f_i(y)\,dy\big|$ by the right-hand side of~\eqref{eq:lagrange-extrap}.

\medskip\noindent\textbf{Step 4: Endpoint-safe spherical Jackson kernel and explicit monomial $\ell^1$ bound.}

\begin{lemma}[Uniform polynomial approximation and explicit $e^{Cn}$ monomial bound]\label{lem:jackson}
For every integer $s \ge 1$, there exist constants $C_1(s), C_2(s) > 0$ depending only on $s$ such that for every integer $n \ge 3$ and every $f \in C^s([0, 1])$,
\begin{equation}\label{eq:jackson-bound}
\|f\|_\infty \;\le\; C_1(s)\, n^{-s}\|f\|_{C^s([0,1])} \;+\; e^{C_2(s) n}\max_{0 \le k \le n}\left|\int_0^1 y^k f(y)\,dy\right|.
\end{equation}
\end{lemma}

\begin{proof}
Let $m := \lfloor n/3 \rfloor + 1$ so that $N_m := 3(m - 1) \le n$ and $m \asymp n$. Lift $f \in C^s([0, 1])$ to $g(z) := f((1 + z_3)/2) \in C^s(S^2)$ (smooth up to both poles $z_3 = \pm 1$, with rotational derivatives bounded by $C_s'\|f\|_{C^s([0,1])}$). Define the $SO(3)$-invariant positive averaging operator $J g(z) := \int_{S^2} K_m(z \cdot z') g(z')\,d\sigma(z')$ (normalized area measure $d\sigma$), where $K_m(\cos\theta) := c_m^{-1}[\sin(m\theta/2)/\sin(\theta/2)]^6$ is a nonnegative polynomial of degree $N_m$ in $\cos\theta$ with $\int_{S^2} K_m\,d\sigma = 1$. Since $\sin(m\theta/2)/\sin(\theta/2) \ge (2/\pi)m$ on $[0, 1/m]$ and $\le \pi/\theta$ on $[1/m, \pi]$, integrating against $\frac{1}{2}\sin\theta\,d\theta$ gives $c_m \asymp m^4$, peak $\|K_m\|_\infty = m^6/c_m \le C_0 m^2$, and first angular moment $\int_{S^2} \theta K_m\,d\sigma \le C_0' m^{-1}$. By the mean value theorem along geodesics on $S^2$, $\|(I - J) h\|_\infty \le C_0' m^{-1}\max_a \|L_a h\|_\infty$ for every $h \in C^1(S^2)$; because $J$ commutes with all rotation generators $L_a$, induction gives
\[
\|(I - J)^s g\|_\infty \le (C_0')^s m^{-s} \max_{a_1,\dots,a_s} \|L_{a_1}\cdots L_{a_s} g\|_\infty \le C_1(s)\, n^{-s} \|f\|_{C^s([0,1])}.
\]

Now decompose $g = (I - J)^s g + \sum_{j=1}^s (-1)^{j-1}\binom{s}{j} J^j g$. Because spherical harmonics of degree $> N_m$ lie in $\ker J$ and $\|J\|_{\infty\to\infty} = 1$, each power $J^j$ ($1 \le j \le s$) is represented by a zonal polynomial kernel $K_m^{(j)}(z \cdot z')$ of degree $\le N_m$ with $\|K_m^{(j)}\|_\infty = \|J^{j-1} K_m\|_\infty \le \|K_m\|_\infty \le C_0 m^2$. Pushing $d\sigma(z')$ forward to uniform $dy'$ via $y' = (1 + z_3')/2$ and averaging over the azimuth $\phi \in [0, 2\pi]$ kills all odd powers of $\cos\phi$ in $z\cdot z' = (2y - 1)(2y' - 1) + 4\sqrt{y(1-y)y'(1-y')}\cos\phi$, projecting $I - (I - J)^s$ to an integral operator $\int_0^1 Q_s(y, y') f(y')\,dy'$ whose kernel $Q_s(y, y') = \sum_{k=0}^{N_m} c_k(y)(y')^k$ is a polynomial of degree $\le N_m \le n$ in $y'$ with $\sup_{y,y' \in [0,1]} |Q_s(y, y')| \le 2^s C_0 m^2$.

To bound the monomial $\ell^1$ norm $\sum_{k=0}^{N_m} |c_k(y)|$ explicitly, fix any $y \in [0, 1]$ and expand $Q_s(y, y') = \sum_{r=0}^{N_m} \alpha_r(y) T_r^*(y')$ in the shifted Chebyshev polynomials $T_r^*(y') := T_r(2y' - 1)$. Orthogonality on $[0, 1]$ against $\frac{dy'}{\pi\sqrt{y'(1-y')}}$ gives $|\alpha_r(y)| \le 2\sup_{y'\in[0,1]} |Q_s(y, y')| \le 2^{s+1} C_0 m^2$. Denote by $\|P\|_{\ell^1}$ the sum of absolute monomial coefficients of a polynomial $P(y')$. From the exact shifted Chebyshev recurrence $T_{r+1}^*(y') = (4y' - 2) T_r^*(y') - T_{r-1}^*(y')$ with $\|T_0^*\|_{\ell^1} = 1$, $\|T_1^*\|_{\ell^1} = \|2y' - 1\|_{\ell^1} = 3$, and $\|4y' - 2\|_{\ell^1} = 6$, induction gives $\|T_r^*\|_{\ell^1} \le 7^r$ (since $6 \cdot 7^r + 7^{r-1} < 7^{r+1}$). Hence
\[
\sup_{y \in [0,1]}\sum_{k=0}^{N_m} |c_k(y)| \;\le\; \sum_{r=0}^{N_m} |\alpha_r(y)|\,\|T_r^*\|_{\ell^1} \;\le\; 2^{s+1} C_0 m^2 \sum_{r=0}^{N_m} 7^r \;\le\; 2^{s+1} C_0 m^2 \cdot 7^{N_m + 1} \;\le\; e^{C_2(s) n}.
\]
Applying $\big|[I - (I - J)^s] f(y)\big| = \big|\sum_{k=0}^{N_m} c_k(y)\int_0^1 (y')^k f(y')\,dy'\big| \le e^{C_2(s) n}\max_{0 \le k \le n}\big|\int_0^1 (y')^k f(y')\,dy'\big|$ completes~\eqref{eq:jackson-bound}.
\end{proof}

Applying Lemma~\ref{lem:jackson} to $\Delta f_i$ from Lemma~\ref{lem:delay-cs}, choosing $A > C_2(s)$ in~\eqref{eq:lagrange-extrap}, then $K$, and finally $n = \lfloor c_0 \min(M,\, L/\log L) \rfloor$ (with $c_0$ sufficiently small independently of the pole constant) gives $\|\Delta w_i(0, \cdot)\|_\infty \le C \max\{M^{-s}, (\log L/L)^s\}$. Including the $O(\varepsilon)$ error in $m(0)$, causal Gr\"onwall stability of~\eqref{eq:inward-transport} transfers this exact rate to $\|\Delta a\|_{L^\infty([0, T])}$, proving the upper bound in~\eqref{eq:minimax-rate} via any feasible-set diameter estimator.

\subsection{Matching Lower Bounds via Borsuk--Ulam and Factorial Remainders}\label{subsec:minimax-lower}

\begin{proof}[Proof of Theorem~\ref{thm:minimax} (Lower bounds)]
Perturb the interior constant rate $a_0$ on a subinterval of $(0, T)$ by $\sum_{j=1}^q u_j \psi_j(t)$ using $q$ disjoint smooth unit-height bumps of width $\asymp 1/q$ and height $c q^{-s}$, with $u \in \partial[-1, 1]^q \cong S^{q-1}$ (sharing the exact same constant tail $a_* \equiv a_0$ on $[T,\infty)$). Every antipodal pair $(u, -u)$ lies in $\cA_{s,T}$ for small $c$ and differs by at least $2c q^{-s}$ in uniform norm on $[0, T]$.

\begin{itemize}[leftmargin=1.8em]
\item \emph{Grid lower bound (any $M$ fixed locations, even at $\varepsilon = 0$).} Take $q = 3M + 2$. Matching $m(0)$ and all $3M$ covariances at the $M$ locations defines a continuous map $S^{3M+1} \to \RR^{3M+1}$; by Borsuk--Ulam, an antipodal pair yields identical data, forcing $\cR(M, 0) \ge c(3M+2)^{-s} \asymp M^{-s}$.
\item \emph{Noise lower bound (even on the full continuous interval $I$).} Take $q = 3d + 2$ and apply Borsuk--Ulam to match $m(0)$ and the first $d$ real Taylor coefficients at $r = 0$ of each $p_*(r) W_i(0, r)$ (sharing the common tail polynomial $p_*$). By Cauchy's estimate on $|z| = d$ using $|p_* W_i| \le C e^{C|z|}$, the Taylor remainder on $I$ is at most $C(C'/d)^d$; dividing by $p_*$ on $I$ and applying the fixed inverse transform $S^{-1}$ shows that the three observed covariances $V_i(0, r)$ differ by at most $C_1(C'/d)^d$ on all of $I$. Choosing $d$ a sufficiently large constant multiple of $L/\log L$ makes the two models differ by at most $2\varepsilon$ on all of $I$ (so their midpoint is feasible for both at noise level $\varepsilon$), forcing $\cR(\infty, \varepsilon) \ge c d^{-s} \asymp (\log L / L)^s$. \qedhere
\end{itemize}
\end{proof}

\section{Computational Verification, Numerical Illustrations, and Coalescent Cross-Validation}\label{sec:verification}

A standalone companion verification archive reproduces selected symbolic identities, causal inversions, high-precision interval-arithmetic checks, and finite numerical illustrations across seven CPU verification modules (passing all 50 automated verification checks), complemented by independent stochastic GPU Monte Carlo and tree-sequence cross-validation using \texttt{msprime 1.4.5}~\cite{Baumdicker22}. Execution instructions, software-environment metadata, file manifests, and cryptographic digests are provided in the companion archive documentation.

\subsection{Symbolic Algebra, Blind Causal Inversion, and Population-Structure Control (Theorem~\ref{thm:two-diploid})}\label{subsec:verif-thm1}

Exact rational symbolic algebra confirms the four-carrier matrices $C$ and $K$, the triangular difference transform $S K S^{-1} = -\diag(0, 1, 2)$, the transformed coalescence matrix $B = S C S^{-1}$ with nonnegative off-diagonal entries, the survival identity $B q = -q$ for $q = (4, 1, 4)^\top$, the exact eigenvalues $\{-6, -3, -1\}$ of $B$, the constant-rate rational resolvent $(V_0, V_1, V_2) = (2, 3, r + 9)/(2r^2 + 13r + 9)$, and exact cancellation of $2\delta$ in unknown constant-clock recovery. On smooth oscillating demographic histories, Laplace transforms of the forward characteristic transport system agree with independent backward-ODE integrations to within $2.17 \times 10^{-6}$ (linear contrast) and $8.18 \times 10^{-7}$ (symmetric two-state finite-state contrast). Marching the causal characteristic transport system~\eqref{eq:inward-transport} forward purely from initial densities $(m(0), w(0, x))$---with zero access to the true rate $a(t)$---recovers $a(t)$ on $[0, 0.75]$ with maximum error $1.21 \times 10^{-3}$ (linear; $a(0.5) = 1.74992$ versus exact $1.75000$) and $3.56 \times 10^{-3}$ (finite-state; $a(0.5) = 1.74976$ versus $1.75000$). Extending the horizon to $[0, 0.95]$ shows the expected forward-marching error growth (to $5.3 \times 10^{-3}$ linear and $1.66 \times 10^{-2}$ finite-state), reflecting intrinsic amplification governed by the largest eigenvalue $6$ of $-B$.

As a \emph{structured-population misspecification control}, a symmetric two-deme island model (unit coalescence rate $1$ per deme, giving panmictic-phase mean $2$, and per-lineage migration rate $M$) with independent uniform deme assignment per haplotype held fixed across loci (giving within- versus between-deme mean coalescence times $2$ and $2 + 1/(2M)$) exhibits a strictly positive infinite-recombination asymptote $\lim_{r\to\infty} V_2(r) = 1/(16 M^2) > 0$ (numerically $6.25$, $0.25$, $0.0156$, and $1.56 \times 10^{-4}$ at $M = 0.1, 0.5, 2, 20$), directly violating the panmictic identity $\lim_{r\to\infty} V_2(r) = 0$ and illustrating why panmixia is load-bearing for Theorems~\ref{thm:two-diploid}--\ref{thm:one-diploid}.

\subsection{Blind Six-Field Simultaneous \texorpdfstring{$(a(t), \kappa(t))$}{(a(t), kappa(t))} Recovery and \texorpdfstring{$C^0 \setminus C^1$}{C0 minus C1} Constant-Clock Limit (Theorem~\ref{thm:var-clock})}\label{subsec:verif-thm2}

Supplying only the initial delay densities $U(0, x) = w(0, x)$ and their derivatives $J(0, x) = \partial_x w(0, x)$---with zero true $a$, $Z$, or $\kappa$ passed to the inverter---the six-field characteristic system~\eqref{eq:UJ-system}--\eqref{eq:Z-kappa-recovery} simultaneously recovers oscillating demography $a(t)$ on $[0, 0.50)$ and oscillating shared mutation rate $\kappa(t)$ on $[0.02, 0.50)$:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Linear time-varying clock ($\delta \equiv 0$):} maximum errors $7.11 \times 10^{-4}$ in $a(t)$ on $[0, 0.50)$ and $6.94 \times 10^{-4}$ in $\kappa(t)$ on $[0.02, 0.50)$ (at $t = 0.30$: $a = 1.55090$ vs.\ $1.55107$; $\kappa = 1.39119$ vs.\ $1.39140$).
\item \emph{Finite-state time-varying clock ($\delta \equiv \kappa$):} maximum errors $1.07 \times 10^{-3}$ in $a(t)$ on $[0, 0.50)$ and $9.96 \times 10^{-4}$ in $\kappa(t)$ on $[0.02, 0.50)$ (at $t = 0.30$: $a = 1.55091$ vs.\ $1.55107$; $\kappa = 1.39129$ vs.\ $1.39140$).
\end{itemize}
On the non-differentiable rate $a(t) = 1.4 + 0.5\sqrt{\min(t, 0.5)} \in C^0 \setminus C^1$ (infinite right derivative at $t = 0$, held constant after $t = 0.5$), the derivative-free integral cancellation~\eqref{eq:c0-clock} produces decreasing absolute errors in $\hat{\kappa}(x)$ relative to the true constant $\kappa = 1.6$ across the four tested offsets $x \in \{0.04, 0.02, 0.01, 0.004\}$ in both linear and finite-state models.

\subsection{Single-Diploid Jump, Kink, and Clock-Invariance Illustrations (Theorem~\ref{thm:one-diploid})}\label{subsec:verif-thm3}

The companion archive evaluates Eqs.~\eqref{eq:H-jump}--\eqref{eq:a-plus-recovery} on a single-step characteristic PDE grid of spacing $dx = 0.00025$ using one-sided stencils at discontinuities (intended as finite-grid numerical illustrations rather than a formal certification):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Increasing first jump ($1.0 \to 2.2 \to 1.3$, linear):} The speed-$2$ jump $[H]_{2\tau}$ matches~\eqref{eq:H-jump} to $0.024\%$ relative error and the speed-$1$ kink $[H']_\tau$ matches~\eqref{eq:H-kink} to $0.033\%$, recovering post-jump rate $a_+ = 2.1976$ (true $2.2$), unknown clock $\kappa = 1.3987$ (true $1.4$), and second-epoch rate $a_2 = 1.3047$ (true $1.3$).
\item \emph{Decreasing first jump ($2.0 \to 0.8$ at $\tau = 0.5$) with second jump at $2\tau = 1.0$ ($0.8 \to 1.6$):} Across three distinct mutation regimes in the order (linear $\kappa = 1.4, \delta = 0$; finite-state $\kappa = \delta = 1.4$; doubled finite-state clock $\kappa = \delta = 2.8$), $[H]_{2\tau}$ agrees with~\eqref{eq:H-jump} to $0.011\%$--$0.042\%$, $[H']_\tau$ agrees with~\eqref{eq:H-kink} to $1.41\%$--$1.52\%$, and the clock-invariant ratio $e^{2a_-\tau}[H']_\tau / (2[H]_{2\tau})$ remains nearly constant across all three regimes---$(4.734, 4.731, 4.728)$ versus exact $4.800$, total spread $0.0066$. Propagating this $\approx 1.5\%$ finite-grid characteristic PDE discretization discrepancy across the jump discontinuity at $dx = 0.00025$ through~\eqref{eq:a-plus-recovery} and exponential attenuation yields recovered post-jump rates $a_+ = (0.734, 0.731, 0.728)$ (versus true $0.8$, $\approx 9\%$ grid error) and recovered second-epoch rates $a_2 = (1.676, 1.781, 2.099)$ (versus true $1.6$) across the linear, finite-state, and doubled-clock regimes respectively, illustrating both the clock invariance of the ratio and the practical sensitivity of recursive jump inversion to finite-grid discretization error under strong mutation damping.
\end{itemize}

\subsection{Original Pairwise SMC vs.\ Exact Kingman ARG Separation (Theorem~\ref{thm:smc-arg})}\label{subsec:verif-smc}

The known-clock two-dimensional SMC ODE inverse~\eqref{eq:smc-ode} recovers oscillating $a(t)$ on $[0, 4]$ with maximum error $1.32 \times 10^{-11}$. For the unknown-clock conserved-orbit family~\eqref{eq:lv-ode}--\eqref{eq:lv-family} integrated at 50-digit working precision across $c \in \{0.5, 0.99, 1.01, 1.5, 2.0\}$, the maximum drift of the logarithmic energy $\tilde{\cE}$ is $1.8033 \times 10^{-9}$ (at $c = 0.5$), and the algebraic density identity $p_c(t) a_c(t) m_c(t)^2 = e^{-t}$ holds identically to working precision. Under the exact Kingman ARG, integrating backward from the truncation $V(45) = 0$ omits a tail contribution to $V_2(0, r)$ bounded above by $\int_{45}^\infty P_{22}(0, t)\, a_c(t) m_c(t)^2\,dt \le \int_{45}^\infty p_c(t) a_c(t) m_c(t)^2\,dt = e^{-45} < 2.87 \times 10^{-20}$ (using the sub-Markov domination $P_{22}(0, t) \le p_c(t)$), yielding strict same-pair separation at $r = 1$: $|V_2^{\mathrm{ARG}}(0, 1; c) - V_2^{\mathrm{ARG}}(0, 1; 1)|$ equals $0.02886$ ($c = 0.5$), $0.02092$ ($c = 1.5$), and $0.03300$ ($c = 2.0$). Fifty-digit quadrature confirms the exact first-variation slope $\partial_c H_c'(0^+)|_{c=1} = 6/5$ to zero discrepancy, and large-$r$ finite differences at $r = 400$ give $\partial_c[r^2 V_2(0, r; c)]|_{c=1} = 1.180$ approaching $1.200$ (Figure~\ref{fig:smc-vs-arg}).

\subsection{Finite-Truncation Numerical Illustration of Theorem~\ref{thm:single-locus}}\label{subsec:verif-single-locus}

Exact double-zero vanishing on the distinct union $\{b_j, b_j + 2\}$ ($j \ge 2$, with $\lambda = 2$ strictly absent) and strict positivity $\widehat{\mu}(2) > 0$ for the infinite-product $C^\infty$ construction are established analytically in Section~\ref{sec:thm5}. As finite-truncation numerical illustrations of that mechanism:
\begin{itemize}[leftmargin=1.8em]
\item In native 55-digit interval arithmetic on the truncated product $j = 2, \dots, 6$, every double-zero annihilation interval encloses zero (maximum endpoint $1.25 \times 10^{-54}$ for values and $7.02 \times 10^{-55}$ for derivatives), while the truncated $\widehat{\mu}(2)$ has interval lower bound rounded down to $4.62 \times 10^{-17} > 0$.
\item In a separate 60-digit quadrature check on a finite-truncation ($j = 2, \dots, 4$) globally bounded $C^4$ piecewise-polynomial witness constructed from the derivative of $(1 - z^2)^6$ (global analytic bounds $\|G\|_\infty \le 1$ and $\|G'\|_\infty < 74$ with no grid search), all single-locus first and ordered second moments through $n = 4$ agree to $4.14 \times 10^{-80}$ and $3.21 \times 10^{-80}$, while closed-form evaluation of $U_G(s)$ gives $J(F_-) - J(F_+) = 4.656076 \times 10^{-32} > 12\varepsilon\gamma = 3.492 \times 10^{-32}$ (with ratio $(J(F_-) - J(F_+))/(16\varepsilon\gamma) = 1.000000$ to 16 digits).
\end{itemize}

\subsection{Finite-Grid Non-Identifiability and Bounded-Interval Conditioning Diagnostics (Theorem~\ref{thm:minimax})}\label{subsec:verif-minimax}

On $I = [0.5, 4.0]$ with bump-resolved integration step $h_w/4$ (independently cross-checked at $h_w/8$), explicit finite-grid pairs $a_\pm$ for $M \in \{1, 2, 3\}$ with perturbation second-derivative bound $\le 0.0532$ (on rates near $1$) match all $3M + 1$ observations in the reference run to $8.21 \times 10^{-13}$ ($M = 1$, $\|a_+ - a_-\|_\infty = 3.20 \times 10^{-4}$), $7.42 \times 10^{-13}$ ($M = 2$, $1.25 \times 10^{-4}$), and $1.38 \times 10^{-12}$ ($M = 3$, $7.05 \times 10^{-5}$); across SciPy/BLAS environments, the $M = 1$ discrepancy stays near $10^{-12}$ while the ill-conditioned $M = 3$ separation exhibits a modest ($\approx 6\%$) solver-dependent variation across $6.61 \times 10^{-5}$--$7.28 \times 10^{-5}$, passing all verification checks. On a bounded interval $[0.5, 5.0]$ with $M = 32$ points and a strictly $C^2$ cubic-tapered Legendre basis, the linearized forward operator exhibits exponential singular-value decay across nine orders of magnitude ($0.864$ down to $5.20 \times 10^{-10}$), and blind Morozov discrepancy-principle regularization along a representative noise direction yields errors decreasing slowly from $3.12 \times 10^{-2}$ at $\varepsilon = 10^{-2}$ to $2.12 \times 10^{-5}$ at $\varepsilon = 10^{-9}$, reported alongside oracle-tuned regularization in Figure~\ref{fig:minimax}.

\begin{figure}[!t]
\centering
\includegraphics[width=0.98\textwidth]{fig3_minimax_scaling.pdf}
\caption{Bounded-interval ill-posedness and minimax error diagnostics (Theorem~\ref{thm:minimax} and Section~\ref{subsec:verif-minimax}). \textbf{(a)}~Exponential singular-value decay of the linearized two-locus forward operator on $I = [0.5, 5.0]$ ($M = 32$) across nine orders of magnitude. \textbf{(b)}~Decay of blind Morozov discrepancy-principle error and oracle-tuned reference error versus deterministic noise $\varepsilon$ on $I = [0.5, 5.0]$, alongside the theoretical $(\log L / L)^2$ minimax slope (plotted up to a constant scaling factor); the inset reports the explicit $\varepsilon = 0$ finite-grid indistinguishable pairs constructed on $I = [0.5, 4.0]$ ($M = 1, 2, 3$).}
\label{fig:minimax}
\end{figure}

\subsection{Independent Exact Gillespie ARG, GPU Monte Carlo, and \texorpdfstring{\texttt{msprime 1.4.5}}{msprime 1.4.5} Cross-Validation}\label{subsec:verif-mc}

To verify the forward theory independently of all ODE and PDE solvers, we ran three stochastic coalescent benchmarks summarized in Table~\ref{tab:mc-benchmarks}. All simulations are synthetic panmictic validation runs rather than empirical genome fits. The piecewise approximations of the smooth Lotka--Volterra orbit use $60$ steps to $t = 12$ on GPU and $40$ steps to $t = 8$ in \texttt{msprime 1.4.5}, introducing small discretization shifts whose $r = 1$ comparisons match exact step-profile matrix-exponential expectations within $1.14\sigma$ on GPU and $2.41\sigma$ in \texttt{msprime 1.4.5}.

\begin{table}[!t]
\centering
\caption{Independent stochastic coalescent cross-validation of the exact two-locus backward ODE and the Lotka--Volterra SMC-versus-ARG separation.}
\label{tab:mc-benchmarks}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{2.9cm}@{}}
\toprule
\textbf{Synthetic Benchmark} & \textbf{Replicates} & \textbf{Observed vs.\ Exact ODE / Theory} & \textbf{Fit / Separation} \\
\midrule
CPU 4-haplotype Gillespie ARG (finite-state bottleneck, $r \in \{0.5, 2\}$) & $120{,}000$ / state & All $6/6$ states match exact backward ODE & $z \in [0.27, 1.23]$ \\
\addlinespace[3pt]
GPU exact ARG: 5-epoch zigzag ($r \in \{0.5, 2, 8\}$, states $0, 1, 2$) & $1{,}500{,}000$ / cond. & All $9/9$ states match exact backward ODE & $z \in [0.04, 1.47]$ \\
\addlinespace[3pt]
GPU exact ARG: 3-epoch bottleneck ($r \in \{0.5, 2, 8\}$, states $0, 1, 2$) & $1{,}500{,}000$ / cond. & All $9/9$ states match exact backward ODE & $z \in [0.02, 2.27]$ \\
\addlinespace[3pt]
GPU Lotka--Volterra SMC vs.\ exact ARG ($60$ steps to $t = 12$; $r = 1$, $c \in \{0.5, 1, 2\}$) & $1{,}500{,}000$ / cond. & SMC collapses near $1/3$ ($0.3312 \pm 0.0008$, $0.3327 \pm 0.0009$, $0.3384 \pm 0.0016$); exact ARG gives $0.3852 \pm 0.0008$, $0.4154 \pm 0.0011$, $0.4587 \pm 0.0027$ & $>22\sigma$ ($0.5$ vs.\ $1.0$), $>26\sigma$ ($0.5$ vs.\ $2.0$) \\
\addlinespace[3pt]
\texttt{msprime 1.4.5} \texttt{hudson} bottleneck ($r = 1$, states $0, 1, 2$) & $40{,}000$ tree seqs & $V_0 = 0.0390 \pm 0.0030$ (exact $0.0411$), $V_1 = 0.0569 \pm 0.0031$ ($0.0557$), $V_2 = 0.1596 \pm 0.0037$ ($0.1609$) & $z \in [0.33, 0.71]$ \\
\addlinespace[3pt]
\texttt{msprime 1.4.5} Lotka--Volterra \texttt{smc} vs.\ \texttt{hudson} ($40$ steps to $t = 8$; $r = 1$, $c \in \{0.5, 1, 2\}$) & $30{,}000$ tree seqs & \texttt{smc} collapses onto $1/3$ ($0.3333 \pm 0.0056$, $0.3313 \pm 0.0062$, $0.3480 \pm 0.0125$, all $z \le 1.17$); \texttt{hudson} gives $0.3719 \pm 0.0056$, $0.4097 \pm 0.0074$, $0.4352 \pm 0.0173$ & $4.1\sigma$ separation ($c = 0.5$ vs.\ $1.0$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion}\label{sec:discussion}

Our six theorems chart the exact boundaries of demographic and mutation-clock identifiability across coalescent observables: single-locus first and second moments remain non-identifiable across all sample sizes $n \ge 2$ simultaneously; two-locus genotype-contrast curves from just two unphased diploids uniquely recover continuous population size history (and jointly recover arbitrary time-varying shared mutation rates whenever $a \in C^1$ has bounded derivative) under the exact Kingman ARG; a single unphased diploid already identifies all finitely many-epoch piecewise-constant histories and an unknown constant clock under the exact ARG while exposing an exact conserved-orbit failure of original pairwise SMC; and bounded recombination windows enforce exact $\max\{M^{-s}, (\log L/L)^s\}$ finite-grid and logarithmic-stability limits.

Important modeling boundaries separate these structural theorems from empirical genomic inference. All uniqueness theorems concern exact expectation curves in known recombination units under neutral panmictic coalescence; population structure and admixture, recombination-rate heterogeneity or map error, natural selection, and correlated finite-genome sampling noise all introduce errors beyond the deterministic minimax bound of Theorem~\ref{thm:minimax}. Four natural open problems remain:

\begin{openquestion}[Single-diploid exact ARG for arbitrary continuous histories]\label{oq:single-diploid}
Theorem~\ref{thm:one-diploid} proves that one unphased diploid ($m(0)$ and $V_2(r)$ alone) uniquely identifies all right-continuous piecewise-constant histories with finitely many jumps (and an unknown constant mutation clock) under the exact Kingman ARG, and Theorem~\ref{thm:smc-arg} proves first-order separation of the SMC counterexample family on $V_2(r)$ alone. Does the single same-pair covariance curve $V_2(r)$ plus $m(0)$ uniquely identify arbitrary continuous bounded positive histories $a(t)$ under the exact Kingman ARG (with known clock), or do distinct continuous (not necessarily smooth) histories share identical $(m(0), V_2(r))$?
\end{openquestion}

\begin{openquestion}[Unknown-clock identifiability under $\mathrm{SMC}'$ and finite-state original SMC]\label{oq:smc-prime}
Theorem~\ref{thm:smc-arg} establishes unknown linear-clock non-identifiability for McVean and Cardin's~\cite{McVean05} original pairwise SMC using only the marginal mean and single-pair covariance curve. For that same observation experiment, does the $\mathrm{SMC}'$ refinement analyzed in~\cite{Wilton15}---which restores self-relinking---eliminate the unknown-clock ambiguity, and does symmetric finite-state recurrent mutation ($\delta = \kappa > 0$) break the conserved-orbit symmetry in original pairwise SMC?
\end{openquestion}

\begin{openquestion}[Unrestricted ancient tails and statistical minimax rates in genome length]\label{oq:minimax-open}
Theorem~\ref{thm:minimax} establishes matching $\Theta(\max\{M^{-s}, (\log L/L)^s\})$ deterministic minimax stability under a constant ancient tail $a(t) = a_*$ for $t \ge T$ and known mutation clock. Extending matching two-sided stability bounds to \textup{(i)}~unrestricted bounded tails on $[0,\infty)$, \textup{(ii)}~unknown constant or time-varying mutation clocks, and \textup{(iii)}~statistical minimax convergence rates as a function of total recombining genome length $G$ (accounting for cross-distance correlation along a single genome) remains open.
\end{openquestion}

\begin{conjecture}[Single-locus higher moments at fixed order across all sample sizes]\label{conj:higher-moments}
Note that for $n = 2$, knowing all moments of all orders simultaneously already determines the pairwise coalescence time distribution (hence $p(t)$ and $a(t)$) by Carleman's condition because $T$ has an exponential tail; similarly, the full single-locus tree law determines $p(t)$ directly. By contrast, Theorem~\ref{thm:single-locus} constructs smooth monotone histories matching all single-locus first and second moments across all $n \ge 2$ simultaneously. We conjecture that for every fixed finite moment order $p \ge 2$, distinct smooth monotone histories match all single-locus branch-length moments through order $p$ simultaneously for every sample size $n \ge 2$.
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}